\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi
\usepackage[expansion=false]{microtype}
\usepackage{amssymb}
\usepackage[margin=2.6cm]{geometry}
\usepackage[hidelinks,pdfusetitle=false]{hyperref}
\hypersetup{pdfauthor={Jianuo Xu},pdftitle={Every bilateral weighted shift has a nontrivial hyperinvariant subspace}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathbb D}
\newcommand{\cB}{\mathcal B}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\conj}[1]{\overline{#1}}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ran}{ran}

\title[Bilateral weighted shifts]{Every bilateral weighted shift\\
has a nontrivial hyperinvariant subspace}
\author{Jianuo Xu}
\date{Version 3, 26 December 2026}

\begin{document}

\begin{abstract}
Every nonzero bilateral shift with scalar weights on a complex Hilbert
space has a nonzero proper closed subspace invariant under its full
commutant. This answers Question~23 of Shields. A dimension estimate
on finite cyclic groups yields two normalized sequences with vanishing
cross-correlation and bounds determined by a prescribed weight and its
reciprocal. We obtain translation invariant subspaces on weighted sequence
spaces and locally compact groups, and treat generalized shifts on Banach
spaces. We prove the finite multiplicity theorem over both scalar fields
and give a finite-rank criterion for arbitrary Banach fibres.
For operator weights on a Hilbert fibre, a nonscalar strong subsequential
limit of the positive roots of the forward products suffices, without
invertibility. We obtain a strictly increasing family of hyperinvariant
subspaces in Problem~4.4 of Hamid and Pearcy. For every weighted Hardy
space in the class of Esterle and Volberg we construct a single normalized
zero-free noncyclic function by nearest approximation. A variational
argument extends the separation to Banach spaces of analytic functions
and yields a hyperinvariant subspace with division. We determine when
functions with nondense bounded analytic multiples are dense among
normalized zero-free functions in the weighted Hardy spaces.
\end{abstract}

\maketitle
\raggedbottom

\section{Introduction}

A weight changes the cost of translating a sequence without changing
which coordinates a translation moves. This elementary observation leads
to three questions. Can two nonzero vectors, one in the weighted space
and one in its dual, have zero pairing after \emph{every} integer
translation? If the coordinates are themselves vectors, can a proper
closed subspace be invariant under \emph{every} operator commuting with
the shift? On the nonnegative integers, can a single analytic function
with no zero in the disc fail to generate the space by its forward
translates? We treat these questions by constructing separating
functionals or subspaces. The source of the separation changes from
finite-dimensional orthogonality to spectral growth and then to
approximation by zero-free functions.

The scalar question goes back to Shields \cite{Shields} and the
translation problem studied by Domar \cite{Domar1981}. The operator and
analytic questions take particular forms in Hamid and Pearcy
\cite[Problem~4.4]{HP} and in the paragraph following Problem~3 of
Esterle and Volberg \cite[p.~218]{EV2002}. We state the scalar results
first, then describe how the two further questions differ from them.
Readers interested in the latter can go directly to
Sections~\ref{sec:growth} and~\ref{sec:single}.

\subsection{The scalar problem}
We work over $\C$ unless otherwise specified. In the title, a bilateral weighted shift
is a nonzero operator with scalar weights. Individual weights may vanish. The zero operator
commutes with every bounded operator and has no nontrivial hyperinvariant subspace.
A closed linear subspace is \emph{hyperinvariant} for an operator if it is invariant under
every bounded linear operator commuting with it.

A \emph{weight} on $\Z$ is a function $w:\Z\to(0,\infty)$ such that
\begin{equation}\label{eq:weight}
\sup_{n\in\Z}\max\Bigl\{\frac{w(n+1)}{w(n)},\frac{w(n)}{w(n+1)}\Bigr\}<\infty .
\end{equation}
For $1\le p<\infty$ let $\ell^p(\Z,w)$ be the Banach space of all $a:\Z\to\C$ with
$\sum_n\abs{a(n)w(n)}^p<\infty$, and let $c_0(\Z,w)$ be the space of all $a$ with $a(n)w(n)\to0$ as
$\abs n\to\infty$. By \eqref{eq:weight} the shift $(Sa)(n)=a(n-1)$ is bounded and invertible on these
spaces. A closed subspace $M$ is \emph{translation invariant} if $SM=M$, and it is \emph{nontrivial}
if it is neither $\{0\}$ nor the whole space.

\begin{center}
\emph{Does $\ell^p(\Z,w)$ have a nontrivial translation invariant subspace for every weight $w$?}
\end{center}

For $p=2$ the question is equivalent to the existence of a nontrivial hyperinvariant
subspace for every nonzero bilateral weighted shift on Hilbert space. Atzmon
\cite[p.~1410]{Atzmon2001} identifies this as Question~23 of Shields \cite{Shields}.
A zero weight gives a nontrivial kernel. For injective noninvertible
shifts see \cite[p.~393]{CPS} or the proof of Theorem~\ref{thm:gbws}. For an invertible shift with weights $\alpha_n$,
set $a_0=1$, $a_{n+1}=\alpha_n a_n$ and $w(n)=\abs{a_n}$. Multiplication
by $a_n$ identifies $\ell^2(\Z,w)$ isometrically with $\ell^2(\Z)$ and
intertwines $S$ with the given shift.

The commutant of $S$ is the strong closure of the Laurent polynomials in $S$
\cite[p.~393]{CPS}. Indeed, put $(D_tx)(n)=e^{int}x(n)$. If $CS=SC$,
then $D_tCD_{-t}$ commutes with $S$ since $D_tSD_{-t}=e^{it}S$.
This family is strongly continuous by finite approximation. Its $k$th Fourier
coefficient $B_k$ has entries only on $i-j=k$. Thus $S^{-k}B_k$ is diagonal
and commutes with $S$, so is scalar. The Fej\'er means at zero converge
strongly to $C$. Since the commutant is strongly closed, this proves the
claim. Hence $M$ is hyperinvariant for $S$ if and only if $SM=M$.

Domar \cite[pp.~135--136]{Domar1981} considered the two-sided question for $\ell^p$ and
$c_0$ on $\Z$. On $\R$ he proved existence for positive measurable weights with
$\sup_{x\in\R,\,|t|\le1}w(x+t)/w(x)<\infty$ \cite[Theorem~4]{Domar1981}.
Borichev \cite[pp.~286--287]{Borichev} relates Domar's later work
\cite{Domar1983} to the Titchmarsh convolution theorem for functions
that decay rapidly on one half-line. The distinction between one-sided and
two-sided invariance matters here. In Borichev's account of the discrete
convolution theorem \cite[pp.~179--180]{Borichev1989}, the weights $v_n$
satisfy $(\log v_n)/n\to-\infty$ as $\abs n\to\infty$. This is incompatible
with \eqref{eq:weight}, which bounds $\abs{\log w(n)-\log w(0)}$ by a
constant times $\abs n$. For the spaces considered there, Borichev
\cite[Theorem~2 and the paragraph following it, p.~181]{Borichev1989}
distinguishes subspaces satisfying $SM\subsetneq M$ from those satisfying
$SM=M$ and leaves the existence question for the latter open.

On $\Z$, Domar \cite[\S4]{Domar1997}
constructed an annihilating pair by sampling an entire function when $\log w$ is
odd with bounded first differences and absolutely summable second differences.

As summarized by Atzmon \cite[p.~2050]{Atzmon2005}, for $p=2$ other cases include $\sum_n\abs{\log w(n)}/(1+n^2)<\infty$
\cite{Atzmon1984}, non-increasing weights equal to $1$ on the nonnegative integers
\cite{Esterle1997}, and even weights \cite{Atzmon2000}. The same account describes the reduction of Apostol \cite{Apostol} to
$\log w(n)=o(\abs n)$. The question also appears in \cite[p.~190]{EV2002} and,
for invertible scalar shifts, in \cite[Problem~4.3]{HP}.
K\'erchy and Pearcy announced the scalar Hilbert space result in
\cite[v1, Corollary~33]{KP}. Their withdrawal notice \cite[v2]{KP} reports
a counterexample by Hari Bercovici to their Theorem~3.

\subsection{From the scalar estimate to invariant subspaces}
We first construct two sequences with prescribed decay. Their pairing is bilinear,
with no complex conjugation. In duality brackets $\ip{x}{\xi}=\xi(x)$
for a linear functional $\xi$. When both arguments are Hilbert space
vectors we use the inner product linear in the second argument.

\begin{theorem}\label{thm:pair}
Let $\varphi:\Z\to\R$ satisfy $\abs{\varphi(n+1)-\varphi(n)}\le L$ for all $n$, and put
$K=\sqrt{11}\,e^{8(L+2)}$. There are $f,y:\Z\to\C$ with $f(0)=y(0)=1$ such that for all $n,m\in\Z$
\begin{gather}
\abs{f(n)}\le \frac{K\,e^{\varphi(0)-\varphi(n)}}{1+n^2},\qquad
\abs{y(n)}\le \frac{K\,e^{\varphi(n)-\varphi(0)}}{1+n^2},\label{eq:bounds}\\
\sum_{n\in\Z}f(n)\,y(n+m)=0.\label{eq:corr}
\end{gather}
\end{theorem}

The series in \eqref{eq:corr} converges absolutely, since
$\abs{f(n)y(n+m)}\le K^2 e^{L\abs m}/(1+n^2)$. If $\varphi=\log w$, then
$f\in\ell^p(\Z,w)$, and by \eqref{eq:corr} all translates of $f$ are annihilated by the functional
$a\mapsto\sum_na(n)y(n)$. This gives the first consequence.

\begin{corollary}\label{cor:lp}
For every weight $w$ on $\Z$ and every $1\le p<\infty$, the space $\ell^p(\Z,w)$ has a nontrivial closed
translation invariant subspace. The same holds for $c_0(\Z,w)$.
\end{corollary}

The next theorem concerns the generalized bilateral weighted shifts of Atzmon \cite[\S5]{Atzmon1984}.
He proved it when $\inf_n\abs{\alpha_n}=0$ and when all $\alpha_n\ne0$ and a two-sided logarithmic sum is
finite \cite[Theorem~5.1]{Atzmon1984}. Atzmon \cite[p.~34]{Atzmon1984}
describes this theorem as an extension of work of Gellar and Herrero \cite{GH}.

\begin{theorem}\label{thm:gbws}
Let $E$ be a complex Banach space and let $(e_n)_{n\in\Z}$ be a sequence of unit vectors in $E$ whose
linear span is dense. Assume that there are $e_n^*\in E^*$ with $\ip{e_n}{e_m^*}=\delta_{nm}$ and
$\sup_n\norm{e_n^*}<\infty$. Let $A\ne0$ be a bounded operator on $E$ such that
$Ae_n=\alpha_ne_{n+1}$ for all $n\in\Z$, where $\alpha_n\in\C$. Then $A$ has a nontrivial closed
hyperinvariant subspace.
\end{theorem}

If $E$ is a Hilbert space and $(e_n)$ is an orthonormal basis, this is the positive answer to Shields's
question. The result extends to shifts of finite multiplicity.

\begin{theorem}\label{thm:matrix}
Let $V$ be a complex normed space of finite dimension, let $1\le p\le\infty$, and let $T\neq0$ be a
bounded operator on $\ell^p(\Z,V)$ of the form $(Tx)(n+1)=A_nx(n)$, $n\in\Z$, with linear maps
$A_n:V\to V$. Then $T$ has a nontrivial closed hyperinvariant subspace.
\end{theorem}

For shifts of finite multiplicity on Hilbert space, Hazarika and Das
\cite[abstract]{HD} obtain a nontrivial invariant subspace for the spectral
radius algebra when one of its diagonal components is proper. The finite-dimensional hypothesis
in Theorem~\ref{thm:matrix} is essential. The examples of OpenAI
\cite[Theorem~1.1]{OpenAI} and M\"uller and Tomilov \cite[Theorem~5.2]{MT} are
bilateral shifts on $\ell^2(\Z,H)$ with $\dim H=\infty$ and commuting positive
multiplication operators as weights. They have no nontrivial hyperinvariant
subspace. Their weights are not uniformly bounded below, so these examples do
not decide the case of invertible shifts of infinite multiplicity.
See also \cite[Problem~4.4]{HP} for a special class of weights.
Remark~\ref{rem:scalars} extends Theorem~\ref{thm:matrix} to real scalars.
Remark~\ref{rem:infinite} gives a sufficient condition on a Banach fibre of
arbitrary dimension.

Let $G$ be a locally compact Hausdorff group with regular left Haar measure $dx$.
We use the Borel $\sigma$-algebra. Regularity means outer regularity on Borel sets
and inner approximation of open sets by compact sets. No countability assumption
on $G$ is needed. A weight on $G$ is a Borel
function $w:G\to(0,\infty)$ which is bounded and bounded away from $0$ on every compact set and satisfies
\begin{equation}\label{eq:Gweight}
W(s):=\sup_{x\in G}\frac{w(sx)}{w(x)}<\infty\qquad(s\in G).
\end{equation}
Then the left translations $(\lambda_sF)(x)=F(s^{-1}x)$ are bounded on the space $L^p(G,w)$ of all
measurable $F$ with $\int_G\abs{Fw}^p\,dx<\infty$, modulo equality almost everywhere.
Its norm is $\norm F_{p,w}=\norm{Fw}_p$.

\begin{theorem}\label{thm:group}
Let $G$ be a locally compact Hausdorff group with more than one element, let $w$ be a weight on $G$, and
let $1\le p<\infty$. Then $L^p(G,w)$ has a nontrivial closed subspace that is invariant under all left
translations.
\end{theorem}

For non-compact abelian groups this solves the translation invariant subspace problem as formulated by
Atzmon \cite[pp.~1409--1410]{Atzmon2001}. He proved it for $1<p<\infty$ and weights for which
$w(x^{-1})/w(x)$ is bounded \cite[Theorem~3]{Atzmon2001}. For an extension
to certain nonreflexive spaces, see Atzmon and Godefroy \cite{AG} and
the note added in proof in \cite[p.~1418]{Atzmon2001}.

One point about symmetry is worth making explicit. Atzmon's Theorem~2
\cite{Atzmon2001} assumes that $E$ is closed under the involution
$g^*(x)=\conj{g(x^{-1})}$. Corollary~3.13 of Lomonosov and Shulman
\cite[p.~61]{LS} states a reflexivity assumption and does not explicitly
list this symmetry. The proof on p.~68 uses it when forming the real
subspace of functions $g+g^*$ in $E$. The weight assumptions in
Theorem~\ref{thm:group} alone do not give this symmetry. For example,
on $\Z$ with $w(n)=2^n$, the indicator of the negative integers belongs
to $\ell^p(\Z,w)$ for $1\le p<\infty$, whereas its reflection does not.

Following \cite[(2.1)--(2.4), p.~191]{EV2002}, let $S^+$ be the class of all $\sigma:\{0,1,2,\dots\}\to(0,\infty)$ for which
$\sigma(n+1)/\sigma(n)$ is bounded and bounded away from $0$ and for which
$\sup_{p\ge0}(\sigma(p)/\sigma(n+p))^{1/n}\to1$ and $\sup_{p\ge0}(\sigma(n+p)/\sigma(p))^{1/n}\to1$ as $n\to\infty$.
For $\sigma\in S^+$ let $H^2_\sigma(\D)$ be the Hilbert space of all power series
$h=\sum_{n\ge0}\hat h(n)z^n$ with $\sum_n\abs{\hat h(n)}^2\sigma(n)^2<\infty$. Such series
are holomorphic in the unit disc $\D$. A subspace $N$ with $zN\subset N$ is \emph{zero-free} if no point of
$\D$ is a common zero of all its elements, and its \emph{index} is $\dim(N/zN)$. The following corollary
answers Problem~3 of Esterle and Volberg \cite[p.~218]{EV2002}. Section~\ref{sec:EV}
uses their description of translation invariant subspaces.
Section~\ref{sec:single} gives a second proof and a single generator.

\begin{corollary}\label{cor:EV}
For every $\sigma\in S^+$ the space $H^2_\sigma(\D)$ has a nontrivial closed $z$-invariant subspace that
is zero-free and has index $1$.
\end{corollary}

\subsection{Operator weights and growth on a single fibre}
For scalar invertible shifts the equality $SM=M$ settles the commutant
question. With vector entries even the unweighted shift of multiplicity
two shows why another argument is needed. A fixed line in the fibre
gives a subspace invariant in both directions, but the commutant
contains every constant operator on the fibres. The proof of
Theorem~\ref{thm:matrix} uses finite dimension to analyze the
compressions of the commutant to a single coordinate.

On a Hilbert space of infinite dimension, Hamid and Pearcy
\cite[Definitions~2.1--2.2]{HP} take weights $P_j$ satisfying
$\theta I\le P_j\le I$, where $0<\theta<1$. Both strong limits have
spectrum $[\theta,1]$ and neither endpoint is an eigenvalue of either limit. In the commuting case their
Theorem~4.2 covers different limits and also equal limits in the
presence of a common reducing summand on which the weights act by
suitable scalars. Problem~4.4 asks what happens under commutation
alone within this class. Equal limits with purely continuous spectrum
already illustrate the point. In that case neither a difference between
the ends nor a common eigenvector is available.

For the right shift in Theorem~\ref{thm:matrix}, now with a complex
Hilbert space $H$ in place of $V$, form the ordered products
\[
 W_n=A_{n-1}\cdots A_0,\qquad R_n=(W_n^*W_n)^{1/(2n)}
 \quad(n\ge1).
\]
Theorem~\ref{thm:root} shows that \emph{a nonscalar strong limit of
$R_n$ along one subsequence suffices}. It gives a family of closed
subspaces simultaneously invariant under all operators satisfying
the sampled power inequality \eqref{eq:powerbound}. The spectrum of
the limit detects strict inclusions in the family. For the original
left-moving matrix, reflection puts the negative tail on the forward
side. Its limit gives a strictly increasing chain indexed by
$(\theta,1)$, proving Corollary~\ref{cor:HP}. The restriction on the
point spectra and the hypotheses on the other limit can both be dropped.

Power inequalities occur in the theory of Deddens algebras
\cite{Deddens,PS}. Approximating vectors occur in the growth subspaces
of Haagerup and Schultz \cite[\S3]{HS}. In the present proof a low
spectral cutoff moves with the sampled product, and one tests its
image against a high cutoff on the same fibre. This works without
invertibility or commutation of the weights and for $1\le p\le\infty$.
There is also an indirect solution of the existence part of Problem~4.4
using Ji and Yang \cite[Proposition~3.4]{JY}. We give the deduction
in Section~\ref{sec:growth} and an example in Remark~\ref{rem:moving}
where their fixed-vector inequality fails. No assertion about every
invertible shift of infinite multiplicity follows from these tests.

\subsection{One-sided orbits and division}
Write $Zf(z)=zf(z)$ and $[f]=\overline{\C[z]f}$. In the unweighted
Hardy space, Beurling's theorem \cite[Theorem~IV]{Beurling} describes
the nonzero closed invariant subspaces by inner functions. For example
$\exp(-(1+z)/(1-z))$ is zero-free and generates a proper subspace.
Indeed it is a nonconstant inner function, as one sees from its boundary
values away from $1$. Dividing by its value at zero normalizes it.
For general $\sigma$ this argument loses the isometric action of
inner factors. There are even weights in $S^+$ for which \emph{every
bounded} zero-free analytic function is cyclic
\cite[Theorem~1]{EKS}. We give an example after
Theorem~\ref{thm:single}.

Earlier constructions include the exponential weights
$\sigma(n)=\exp(-n^\alpha)$, $1/2<\alpha<1$, of
\cite[Theorem~5.3]{EV2001}. Borichev, Hedenmalm and Volberg
\cite[Theorem~2.1]{BHV} obtain zero-free noncyclic functions with
additional control of their reciprocals for rapidly decreasing radial
Bergman weights. In the Hilbert case the squares of the coefficient
weights are then moments of a positive measure. Such weights are
log-convex by Cauchy--Schwarz. The adjacent ratio and root conditions
in $S^+$ permit oscillations outside this class. See also the
discussion of partial results in \cite[pp.~218--219]{EV2002}.

Corollary~\ref{cor:EV} locates a space with no common zero. To find
one generator without zeros we instead fix a function with a zero,
say $g(z)=1-2z$, and approximate it as closely as possible by
zero-free functions $f$ with $f(0)=1$. The error is nonzero. Varying
the nearest point by small bounded analytic factors produces a
functional that annihilates every $z^nf$, including $f$. More is true:
if $E=H^2_\sigma(\D)$ then
\[
  \{0\}\ne[f]\ \subseteq\ \overline{E\cap fH^\infty(\D)}
       \ \subsetneq\ E .
\]
The second space includes limits of bounded analytic multiples
whenever those products belong to $E$. We impose no multiplier
assumption on the individual factors. Theorem~\ref{thm:density}
determines exactly when this stronger obstruction is dense among the
normalized zero-free functions.

The proof of Atzmon, Godefroy and Kalton \cite[Theorem~1]{AGK}
already gives a route to the qualitative noncyclicity assertion.
One must retain the point chosen in their closed set, since
nontransitivity alone would not specify a zero-free vector.
Section~\ref{sec:single} explains the deduction. Our distance
estimate for a prescribed target persists, with a constant, in
Banach spaces by a form of Ekeland's principle \cite{Ek}.
Under the backward shift hypothesis of Corollary~\ref{cor:division},
both spaces above admit division at interior zeros and have index
one. The second space is hyperinvariant. This also answers the
division question posed by Esterle \cite[\S1]{Esterle2021}
for the spaces of his Definition~3.1.

\subsection{Scope of the third revision}
The two arguments in Sections~\ref{sec:growth} and~\ref{sec:single}
are new to this version. The results through
Remark~\ref{rem:infinite}, including the real case and the
finite-rank sufficient condition, are retained from the preceding
version \cite{XuV2}. The new proof of Corollary~\ref{cor:EV}
uses neither Theorem~\ref{thm:pair} nor the representation theorem
used in Section~\ref{sec:EV}. Section~\ref{sec:lean} records the Lean
statements and separates the two proofs. The deductions from
\cite{JY,AGK} are included to specify the relation with earlier work.
We make no priority claim for the existence conclusions.

\subsection{Proof of the scalar estimate in outline}
We look for $f$ and $y$ on a finite cyclic group $G=\Z/N\Z$ first. There, pairs with vanishing
cross-correlation are plentiful. We take $f$ from the space $V_d$ of trigonometric
polynomials with frequencies $0,\dots,d-1$ and $\conj y$ from its orthogonal complement.
Both spaces are translation invariant. We have to find a $d$ for which $f$ and $y$ can be normalized by $f(0)=y(0)=1$ and
satisfy bounds that do not depend on $N$. These bounds must be slightly better than what the weight asks
for, since otherwise the mass could escape to infinity as $N\to\infty$. If this were impossible for
every $d$, then there would be a $d$ for which two extremal problems degenerate simultaneously, one for
$V_d$ and one for $V_{d+1}^\perp$. Now multiplication by $(z-a)^4$, with $a$ close to $1$, maps $V_d$ into
$V_{d+4}$ and changes the weight by exactly the factor that we want to gain. In this way we would obtain
a space of dimension at least $N-4$ consisting of functions that are very small at the five points
$0,1,2,3,4$, and this is impossible for reasons of dimension.

\section{Sequences with vanishing cross-correlation}\label{sec:pair}

Subtracting $\varphi(0)$ changes neither the hypothesis nor the bounds in
Theorem~\ref{thm:pair}. We assume throughout this section that $\varphi(0)=0$.

\subsection{The finite model}
Fix an integer $M\ge2$ and put $N=4M$, $G=\Z/N\Z$. We represent the elements of $G$ by the integers $n$
with $-N/2\le n<N/2$, and $\abs n$ denotes the absolute value of this representative. Define $t:G\to\Z$ by
\[
t(n)=\begin{cases} n & \text{if }\abs n\le M,\\ 2M-n & \text{if }M<n<2M,\\ -2M-n & \text{if }-2M\le n<-M.\end{cases}
\]
Then $\abs{t(n+1)-t(n)}=1$ for every $n\in G$, including the step from $2M-1$ to $-2M$. Hence $\varphi_N:=\varphi\circ t$
satisfies
\begin{equation}\label{eq:phiN}
\abs{\varphi_N(n+1)-\varphi_N(n)}\le L\quad(n\in G),\qquad \varphi_N(n)=\varphi(n)\quad(\abs n\le M).
\end{equation}
Let $\zeta=e^{2\pi i/N}$, $a=1+4/N$, and
\[
\Lambda(n)=\log\frac{\abs{\zeta^n-a}}{a-1}\qquad(n\in G).
\]
Then $\Lambda(0)=0$,
\begin{equation}\label{eq:L1}
e^{2\Lambda(n)}=1+\frac{N^2}{4}\,a\,\sin^2\frac{\pi n}{N}\ \ge\ 1+n^2\qquad(n\in G),
\end{equation}
\begin{equation}\label{eq:L2}
\abs{\Lambda(n+1)-\Lambda(n)}\le\log\Bigl(1+\frac\pi2\Bigr)<1\qquad(n\in G).
\end{equation}
For \eqref{eq:L1} use $\abs{\zeta^n-a}^2=(a-1)^2+4a\sin^2(\pi n/N)$, $(a-1)^2=16/N^2$ and
$\abs{\sin(\pi n/N)}\ge2\abs n/N$. For \eqref{eq:L2} note that $\abs{\zeta^{n+1}-a}$ and $\abs{\zeta^n-a}$
differ by at most $\abs{\zeta-1}\le2\pi/N$ and are both at least $a-1=4/N$, so that each of their two
quotients is at most $1+\pi/2$.

\subsection{Translation invariant spaces of functions on \texorpdfstring{$G$}{G}}
Write $\ip gh=\sum_{n\in G}g(n)\conj{h(n)}$. For $0\le d\le N$ let
\[
V_d=\{\,n\mapsto P(\zeta^n):\ P\in\C[z],\ \deg P<d\,\}\subset\C^G .
\]
The characters $\chi_j(n)=\zeta^{jn}$, $0\le j<N$, form an orthogonal basis of $\C^G$. The space $V_d$ is
the span of $\chi_0,\dots,\chi_{d-1}$, and $V_d^\perp$ is the span of $\chi_d,\dots,\chi_{N-1}$. So
$\dim V_d=d$, $V_0=\{0\}$, $V_N=\C^G$, and both $V_d$ and $V_d^\perp$ are \emph{translation invariant}, that
is, invariant under $g\mapsto g(\cdot+m)$ for all $m\in G$.

For $u:G\to\R$ put $\norm g_u^2=\sum_{n\in G}\abs{g(n)}^2e^{2u(n)}$. Let $\delta>0$. We say that a subspace
$V\subset\C^G$ is \emph{$\delta$-small for $u$} if
\[
\abs{g(0)}^2e^{2u(0)}\le\delta\,\norm g_u^2\qquad\text{for all }g\in V.
\]
This property is inherited by subspaces of $V$.

\begin{lemma}\label{lem:move}
Let $V\subset\C^G$ be translation invariant and $\delta$-small for $u$, and suppose that
$\abs{u(n+1)-u(n)}\le\ell$ for all $n\in G$. Then
$\abs{g(j)}^2e^{2u(j)}\le e^{4j\ell}\,\delta\,\norm g_u^2$ for all $g\in V$ and all integers $j\ge0$.
\end{lemma}

\begin{proof}
Applying the definition to $g(\cdot+j)\in V$ and using $u(n)\le u(n+j)+j\ell$ gives
\[
\abs{g(j)}^2e^{2u(0)}\le\delta\sum_{n\in G}\abs{g(n+j)}^2e^{2u(n)}\le e^{2j\ell}\,\delta\,\norm g_u^2 .
\]
It remains to multiply by $e^{2u(j)-2u(0)}\le e^{2j\ell}$.
\end{proof}

Let $q(n)=(\zeta^n-a)^4$ for $n\in G$. This function has no zeros because $a>1$. Hence
\begin{equation}\label{eq:q}
\abs q=(a-1)^4e^{4\Lambda},\qquad qV_d\subset V_{\min(d+4,N)},\qquad \dim(qV_d)=d .
\end{equation}

\subsection{The main lemma}
Put
\[
u_+=\varphi_N+2\Lambda,\qquad u_-=\varphi_N-2\Lambda,\qquad \ell=L+2,\qquad
\delta=\tfrac1{11}\,e^{-16\ell}.
\]
By \eqref{eq:phiN} and \eqref{eq:L2}, the functions $u_+$ and $-u_-$ change by at most $\ell$ from $n$ to
$n+1$, for every $n\in G$.

\begin{lemma}\label{lem:main}
There is a $d\in\{0,1,\dots,N\}$ such that $V_d$ is not $\delta$-small for $u_+$ and $V_d^\perp$ is not
$\delta$-small for $-u_-$.
\end{lemma}

\begin{proof}
Suppose that for every $d$ the space $V_d$ is $\delta$-small for $u_+$ or $V_d^\perp$ is $\delta$-small for
$-u_-$. The space $V_0=\{0\}$ is $\delta$-small for $u_+$, and $V_N=\C^G$ is not, since it contains the
indicator function of $\{0\}$ and $\delta<1$. Let $d$ be the largest index for which $V_d$ is
$\delta$-small for $u_+$. Then $d<N$, and $V_{d+1}^\perp$ is $\delta$-small for $-u_-$. Put
$d'=\min(d+4,N)$. As $d'\ge d+1$, the subspace $V_{d'}^\perp\subset V_{d+1}^\perp$ is $\delta$-small for
$-u_-$, too. Consider
\[
X=e^{u_-}q\,V_d,\qquad Z=e^{-u_-}V_{d'}^\perp .
\]

(i) $X\perp Z$. Indeed, for $g\in V_d$ and $h\in V_{d'}^\perp$ we have
$\ip{e^{u_-}qg}{e^{-u_-}h}=\ip{qg}h=0$, because $qg\in V_{d'}$.

(ii) $\dim X+\dim Z=d+N-d'\ge N-4$. The functions on $G$ that vanish outside $\{0,1,2,3,4\}$ form a space
of dimension $5$, since $N\ge8$. Its intersection with $X\oplus Z$ is nonzero.
Thus some $x\in X$ and $z\in Z$ have $x+z\ne0$ supported on $\{0,1,2,3,4\}$.

(iii) Let $0\le j\le4$. Write $z=e^{-u_-}h$ with $h\in V_{d'}^\perp$. By Lemma~\ref{lem:move}, applied to
$V_{d'}^\perp$ and $-u_-$,
\[
\abs{z(j)}^2=\abs{h(j)}^2e^{-2u_-(j)}\le e^{16\ell}\,\delta\,\norm h_{-u_-}^2=\tfrac1{11}\norm z^2 .
\]
Here $\norm\cdot$ is the norm of $\ell^2(G)$. Write $x=e^{u_-}qg$ with $g\in V_d$. By \eqref{eq:q},
\[
\abs x=(a-1)^4e^{u_-+4\Lambda}\abs g=(a-1)^4e^{u_+}\abs g ,
\]
and Lemma~\ref{lem:move}, applied to $V_d$ and $u_+$, gives $\abs{x(j)}^2\le\tfrac1{11}\norm x^2$.

From (i)--(iii) we obtain
\[
\norm x^2+\norm z^2=\norm{x+z}^2=\sum_{j=0}^4\abs{x(j)+z(j)}^2
\le2\sum_{j=0}^4\bigl(\abs{x(j)}^2+\abs{z(j)}^2\bigr)\le\tfrac{10}{11}\bigl(\norm x^2+\norm z^2\bigr).
\]
Hence $x=z=0$, a contradiction.
\end{proof}

\subsection{Proof of Theorem \ref{thm:pair}}
Take $d$ from Lemma~\ref{lem:main}. As $V_d$ is not $\delta$-small for $u_+$ and $u_+(0)=0$, there is a
$g\in V_d$ with $\abs{g(0)}^2>\delta\norm g_{u_+}^2$. Put $f_N=g/g(0)$. In the same way we get
$h_N\in V_d^\perp$ with $h_N(0)=1$ and $1>\delta\norm{h_N}_{-u_-}^2$. Since $1/\delta=K^2$, this means
\[
\sum_{n\in G}\abs{f_N(n)}^2e^{2\varphi_N(n)+4\Lambda(n)}<K^2,\qquad
\sum_{n\in G}\abs{h_N(n)}^2e^{-2\varphi_N(n)+4\Lambda(n)}<K^2 .
\]
Estimating each term separately and using \eqref{eq:L1} gives, for $-N/2\le n<N/2$,
\begin{equation}\label{eq:Nbounds}
\abs{f_N(n)}\le\frac{K\,e^{-\varphi_N(n)}}{1+n^2},\qquad \abs{h_N(n)}\le\frac{K\,e^{\varphi_N(n)}}{1+n^2}.
\end{equation}
Since $V_d^\perp$ is translation invariant,
\begin{equation}\label{eq:Ncorr}
\sum_{n\in G}f_N(n)\,\conj{h_N(n+m)}=0\qquad(m\in G).
\end{equation}

Now let $M\to\infty$. For fixed $n\in\Z$ we have $\varphi_N(n)=\varphi(n)$ as soon as $M\ge\abs n$, so
the numbers $f_N(n)$ and $h_N(n)$ remain bounded. By a diagonal argument there is a subsequence along which
$f_N(n)\to f(n)$ and $h_N(n)\to h(n)$ for every $n\in\Z$. Put $y=\conj h$. Then $f(0)=y(0)=1$, and
\eqref{eq:bounds} follows from \eqref{eq:Nbounds}. Fix $m\in\Z$. By \eqref{eq:Nbounds} and \eqref{eq:phiN}, the
term with $-N/2\le n<N/2$ in \eqref{eq:Ncorr} is bounded by
\[
\frac{K\,e^{-\varphi_N(n)}}{1+n^2}\cdot K\,e^{\varphi_N(n+m)}\le\frac{K^2e^{L\abs m}}{1+n^2},
\]
and this bound does not depend on $N$. By dominated convergence (where the summand is read as $0$ for $n$
outside $[-N/2,N/2)$), \eqref{eq:Ncorr} turns into \eqref{eq:corr}. \qed

\begin{remark}[Faster decay]\label{rem:k}
Let $k\ge1$ be an integer. If one uses $u_\pm=\varphi_N\pm\frac k2\Lambda$, $q=(\zeta^n-a)^k$, the points
$0,1,\dots,k$, $\ell=L+k/2$ and $\delta=e^{-4k\ell}/(2k+3)$, the same argument (for $N>k$) gives $f$ and $y$ with
$f(0)=y(0)=1$, \eqref{eq:corr}, and
\begin{equation}\label{eq:kbounds}
\abs{f(n)}\le\frac{K_k\,e^{\varphi(0)-\varphi(n)}}{(1+n^2)^{k/4}},\qquad
\abs{y(n)}\le\frac{K_k\,e^{\varphi(n)-\varphi(0)}}{(1+n^2)^{k/4}},\qquad
K_k=\sqrt{2k+3}\;e^{2k(L+k/2)} .
\end{equation}
To see why the limit still works for small $k$, write
$A_n=\abs{f_N(n)}e^{\varphi_N(n)+k\Lambda(n)/2}$ and
$B_n=\abs{h_N(n)}e^{-\varphi_N(n)+k\Lambda(n)/2}$.
Both $\ell^2(G)$ norms are at most $K_k$. In the chosen set of representatives,
$\abs{f_N(n)h_N(n+m)}$ is at most
$A_n B_{n+m}e^{L\abs m}(1+n^2)^{-k/4}$. Cauchy--Schwarz gives
\[
\sum_{\abs n>R}\abs{f_N(n)\,h_N(n+m)}\le K_k^2\,e^{L\abs m}(1+R^2)^{-k/4}\qquad(R>0),
\]
uniformly in $N$. The same bound holds for every finite subsum in the limit,
hence for the full tail. It gives absolute convergence and permits passage to
the limit in the correlation identity even for $k=1$.
\end{remark}

\begin{remark}[Real sequences]\label{rem:real}
In Theorem~\ref{thm:pair} one can choose $f$ and $y$ real, with the same constant $K$. For $0\le d<N/2$ let
$V_d'\subset\R^G$ be the span of the functions $\cos(2\pi jn/N)$ and $\sin(2\pi jn/N)$ with $0\le j\le d$,
and put $V_{-1}'=\{0\}$ and $V_{N/2}'=\R^G$. These spaces and their orthogonal complements in $\R^G$ are
translation invariant, and $\dim V_d'=2d+1$ for $0\le d<N/2$. The function
$\abs q=(1+a^2-2a\cos(2\pi n/N))^2$ is a trigonometric polynomial of degree $2$, so
$\abs q\,V_d'\subset V_{d'}'$ with $d'=\min(d+2,N/2)$, and
$\dim(\abs q\,V_d')+\dim(V_{d'}')^\perp\ge N-4$ for $-1\le d<N/2$. If one replaces $V_d$ by $V_d'$ and $q$ by
$\abs q$, the proofs of Lemma~\ref{lem:main} and of Theorem~\ref{thm:pair} remain valid.

There is also a direct way to obtain the real pair from the two bands used in
\eqref{eq:Ncorr}. Choose $\lambda$ of modulus one with $\lambda^2=\zeta^{1-d}$,
and take the real parts of $\lambda^n f_N(n)$ and $\lambda^n h_N(n)$ on $\Z$.
The values at zero and both bounds are preserved. Twice the product at $n,n+m$
is the real part of
\[
 \lambda^{-m} f_N(n)\conj{h_N(n+m)}
 +\lambda^m\zeta^{(1-d)n} f_N(n) h_N(n+m).
\]
The first term sums to zero by \eqref{eq:Ncorr}. The second has frequencies
between $1$ and $N-1$, since $f_N$ uses $0,\ldots,d-1$ and $h_N$ uses
$d,\ldots,N-1$. Thus the product is periodic and has sum zero, even if the
two real sequences change sign after a period. The same limit argument applies.
\end{remark}

\section{Operators with two-sided orbits}\label{sec:orbits}

\begin{proposition}\label{prop:orbit}
Let $A$ be a bounded operator on a complex Banach space $E$. Assume that there are $x_n\in E$ and $\xi_n\in E^*$,
$n\in\Z$, with
\begin{equation}\label{eq:orbit}
Ax_n=x_{n+1},\qquad A^*\xi_{n+1}=\xi_n,\qquad \ip{x_n}{\xi_m}=\delta_{nm}\qquad(n,m\in\Z),
\end{equation}
and
\begin{equation}\label{eq:orbitbounds}
\sup_n\frac{\norm{x_n}}{\norm{x_{n+1}}}<\infty,\qquad \sup_n\norm{x_n}\,\norm{\xi_n}<\infty .
\end{equation}
Then $A$ has a nontrivial closed hyperinvariant subspace.
\end{proposition}

\begin{proof}
Let $\varphi(n)=\log\norm{x_n}$. By \eqref{eq:orbitbounds} and $\norm{x_{n+1}}\le\norm A\norm{x_n}$ the
differences $\varphi(n+1)-\varphi(n)$ are bounded. Let $f,y$ be as in Theorem~\ref{thm:pair}. By
\eqref{eq:bounds} and \eqref{eq:orbitbounds}, the series
\[
x=\sum_{n\in\Z}f(n)x_n\in E,\qquad \xi=\sum_{n\in\Z}y(n)\xi_n\in E^*
\]
converge absolutely. We have $\ip{x}{\xi_0}=f(0)=1$ and $\ip{x_0}{\xi}=y(0)=1$. In particular $x\ne0$ and
$\xi\neq0$.

Let $C$ be a bounded operator that commutes with $A$. Then
\[
\ip{Cx_{n+1}}{\xi_{m+1}}=\ip{ACx_n}{\xi_{m+1}}=\ip{Cx_n}{\xi_m},
\]
so $c_m:=\ip{Cx_n}{\xi_{n+m}}$ does not depend on $n$. The double series
$\sum_{n,k}f(n)y(k)\ip{Cx_n}{\xi_k}$ converges absolutely. We sum it along the lines $k-n=m$ and get
\[
\ip{Cx}\xi=\sum_{m\in\Z}c_m\sum_{n\in\Z}f(n)y(n+m)=0
\]
by \eqref{eq:corr}. Let $M$ be the closed linear span of all vectors $Cx$, where $C$ runs through the bounded
operators that commute with $A$. The commutant is an algebra containing the identity, so this space is hyperinvariant
for $A$ and contains $x\ne0$. It is contained
in $\ker\xi$, so it is not all of $E$.
\end{proof}

\begin{remark}\label{rem:kappa}
The second condition in \eqref{eq:orbitbounds} can be weakened to
$\norm{x_n}\norm{\xi_n}\le c\,(1+\abs n)^\kappa$ with some $\kappa\ge0$. One then uses \eqref{eq:kbounds} with an
integer $k>2+2\kappa$. Indeed, the two norm series are dominated by constants
times $\sum_n(1+\abs n)^{-k/2}$ and $\sum_n(1+\abs n)^{\kappa-k/2}$,
respectively. Both converge, so the same rearrangement is justified.
\end{remark}

\begin{proof}[Proof of Corollary \ref{cor:lp}]
Apply Proposition~\ref{prop:orbit} to $A=S$, to the coordinate vectors $x_n=\delta_n$, and to the functionals
$\xi_n(a)=a(n)$. We have $\norm{x_n}=w(n)$ and $\norm{\xi_n}=1/w(n)$. A subspace that is hyperinvariant for $S$ is
invariant under $S$ and $S^{-1}$. Equivalently, one may take the common kernel of the
functionals $a\mapsto\sum_na(n)y(n+m)$, $m\in\Z$, with $y$ from
Theorem~\ref{thm:pair} for $\varphi=\log w$. This subspace contains $f$
and excludes $\delta_0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:gbws}]
Put $\beta=\sup_n\norm{e_n^*}$. We have $\abs{\alpha_n}=\norm{Ae_n}\le\norm A$, and since the span of the
$e_n$ is dense, $A^*e_{n+1}^*=\alpha_ne_n^*$ for all $n$.

If $\alpha_n=0$ for some $n$, then $\ker A$ contains $e_n$. It is closed, hyperinvariant and nontrivial, as
$A\ne0$.

Now let $\alpha_n\neq0$ for all $n$. Let $a_0=1$ and $a_{n+1}=\alpha_na_n$ for $n\in\Z$, and put
$x_n=a_ne_n$ and $\xi_n=a_n^{-1}e_n^*$. Then \eqref{eq:orbit} holds, $\norm{x_n}=\abs{a_n}$ and
$\norm{x_n}\norm{\xi_n}\le\beta$. If $\inf_n\abs{\alpha_n}>0$, then
$\norm{x_n}/\norm{x_{n+1}}=1/\abs{\alpha_n}$ is bounded, and Proposition~\ref{prop:orbit} applies.

It remains to consider the case $\inf_n\abs{\alpha_n}=0$, which is due to Atzmon
\cite[Theorem~5.1]{Atzmon1984}. Let $C$ commute with $A$. As in the proof of Proposition~\ref{prop:orbit}, the
number $c_m=\ip{Cx_n}{\xi_{n+m}}$ does not depend on $n$. For $k\ge1$ and all $n\in\Z$ we have
\[
\abs{c_{-k}}\le\norm C\,\beta\,\frac{\abs{a_n}}{\abs{a_{n-k}}}
=\norm C\,\beta\,\abs{\alpha_{n-k}\cdots\alpha_{n-1}}\le\norm C\,\beta\,\norm A^{k-1}\,\abs{\alpha_{n-1}} .
\]
Taking the infimum over $n$ we get $c_{-k}=0$ for all $k\ge1$. Thus $\ip{Ce_n}{e_m^*}=0$ whenever $n\ge0>m$.
The closed linear span of all $Ce_n$ with $n\ge0$ and $CA=AC$ is hyperinvariant. It contains $e_0$, and it is
contained in $\ker e_{-1}^*$.
\end{proof}

\section{Finite multiplicity}\label{sec:matrix}

\begin{proof}[Proof of Theorem \ref{thm:matrix}]
For $v\in V$ let $e_n\otimes v$ be the sequence with value $v$ at $n$ and $0$ elsewhere. Then
$T(e_n\otimes v)=e_{n+1}\otimes A_nv$. We use the coordinate identity
for arbitrary $x$, including when $p=\infty$, where the finitely supported vectors
need not be dense. If some $A_n$ is not injective, then $\ker T$ is a nontrivial closed
hyperinvariant subspace. So let all $A_n$ be invertible. Put $W_0=I$ and $W_{n+1}=A_nW_n$ for $n\in\Z$. For
$m\in\Z$ let
\[
\cB_m=\Bigl\{B\in\End(V):\ \sup_{j\in\Z}\norm{W_{j+m}BW_j^{-1}}<\infty\Bigr\}.
\]

Let $C$ be a bounded operator that commutes with $T$, and define $C_{ij}\in\End(V)$ by
$C_{ij}v=(C(e_j\otimes v))(i)$. Then $\norm{C_{ij}}\le\norm C$. Comparing the coordinates with index $i+1$ of
$CT(e_j\otimes v)=TC(e_j\otimes v)$ we find $C_{i+1,j+1}A_j=A_iC_{ij}$. Hence $W_i^{-1}C_{ij}W_j$ depends only on
$i-j$. Denote it by $B_{i-j}(C)$. From $W_{j+m}B_m(C)W_j^{-1}=C_{j+m,j}$ we see that $B_m(C)\in\cB_m$ for all
$m\in\Z$.

For $v\in V$ and $\psi\in V^*$ let
\[
x_n=e_n\otimes W_nv,\qquad \xi_n(x)=\psi\bigl(W_n^{-1}x(n)\bigr)\quad(x\in\ell^p(\Z,V)),\qquad n\in\Z .
\]
Then $Tx_n=x_{n+1}$, $T^*\xi_{n+1}=\xi_n$, $\ip{x_n}{\xi_m}=\delta_{nm}\psi(v)$, and
\begin{equation}\label{eq:Cx0}
\ip{Cx_0}{\xi_m}=\psi\bigl(B_m(C)v\bigr)\qquad(m\in\Z)
\end{equation}
for every $C$ that commutes with $T$.

\emph{Case 1.} Suppose there are $m\in\Z$, $v\neq0$ and $\psi\ne0$ such that $\psi(Bv)=0$ for all $B\in\cB_m$. Let $M$ be the
intersection of the kernels of all functionals $x\mapsto\ip{Cx}{\xi_m}$, where $C$ runs through the bounded
operators commuting with $T$. This is a closed hyperinvariant subspace. It contains $x_0\neq0$ by
\eqref{eq:Cx0}, and it is contained in $\ker\xi_m$, which is not the whole space.

\emph{Case 2.} Suppose there are no such $m$, $v$, $\psi$. Then $\cB_0$ is an algebra that contains the identity. It has no
invariant subspace $U$ with $\{0\}\ne U\neq V$. Otherwise a vector $v\in U\setminus\{0\}$ and a functional
$\psi\neq0$ that vanishes on $U$ would put us into Case~1 with $m=0$. By Burnside's theorem $\cB_0=\End(V)$. Fix $v$ and
$\psi$ with $\psi(v)=1$. The operator $B=\psi(\cdot)v$ belongs to $\cB_0$. Since
$W_nBW_n^{-1}z=\psi(W_n^{-1}z)W_nv$, there is a constant $c_1$ such that
\begin{equation}\label{eq:c1}
\abs{\psi(W_n^{-1}z)}\,\norm{W_nv}\le c_1\norm z\qquad(n\in\Z,\ z\in V).
\end{equation}
This says that $\norm{x_n}\norm{\xi_n}\le c_1$ for all $n$. As we are not in Case~1 with $m=-1$, there is a
$B\in\cB_{-1}$ with $\psi(Bv)\neq0$. Let $c_2=\sup_n\norm{W_nBW_{n+1}^{-1}}<\infty$. We apply \eqref{eq:c1} to
$z=W_nBv=(W_nBW_{n+1}^{-1})W_{n+1}v$ and obtain
\[
\abs{\psi(Bv)}\,\norm{W_nv}\le c_1c_2\,\norm{W_{n+1}v}\qquad(n\in\Z).
\]
So $\norm{x_n}/\norm{x_{n+1}}$ is bounded, and the claim follows from Proposition~\ref{prop:orbit}.
\end{proof}

\section{Locally compact groups}\label{sec:groups}

\begin{proof}[Proof of Theorem \ref{thm:group}]
We use the convention for the modular function $\Delta$ in which
$\int F(xg)\,dx=\Delta(g)^{-1}\int F(x)\,dx$ for $g\in G$. By \eqref{eq:Gweight}, we have
$\norm{\lambda_sF}\le W(s)\norm F$ for $F\in L^p(G,w)$ and $s\in G$.

\emph{Case 1.} Suppose $G$ has a compact subgroup $K_0$ with more than one element. Let $M$ be the set of all
$F\in L^p(G,w)$ such that for every $k\in K_0$ we have $F(xk)=F(x)$ for almost every $x$. This is a linear
subspace that is invariant under left translations. It is closed, because every convergent sequence in
$L^p(G,w)$ has a subsequence that converges almost everywhere, and right translations map null sets to null
sets. If $g\ge0$ is a nonzero continuous function with compact support, then $x\mapsto\int_{K_0}g(xk)\,dk$ is a
nonzero element of $M$. On the other hand, choose $k\in K_0$, $k\neq e$, and a non-empty relatively compact open
set $U$ with $U\cap Uk^{-1}=\emptyset$. Then $1_U\in L^p(G,w)$ and $1_U(xk)=0\neq1_U(x)$ for $x\in U$, so
$1_U\notin M$.

\emph{Case 2.} Suppose $G$ has no such subgroup. Fix $h\in G$, $h\neq e$. The closure of the subgroup $H$ generated by $h$ is
not compact. By Weil's lemma \cite[Proposition~7.43]{HM}, as quoted in
\cite[\S2.1]{HH}, the group $H$ is then infinite cyclic, discrete and
closed in $G$. Let $B_0$ be a relatively compact open neighbourhood of $e$ with $B_0^{-1}B_0\cap H=\{e\}$. For
$u\in B_0$ we have
\[
\sup_{n\in\Z}\frac{w(uh^n)}{w(h^n)}\le W(u)<\infty,\qquad
\sup_{n\in\Z}\frac{w(h^n)}{w(uh^n)}\le W(u^{-1})<\infty .
\]
Both suprema are Borel functions of $u$. Hence there is a number $R$ such that the set $U$ of all $u\in B_0$ for
which both suprema are at most $R$ has positive measure. Let $\chi$ be the indicator function of $U$. The sets
$Uh^n$, $n\in\Z$, are pairwise disjoint.

Put $w_1(n)=\Delta(h)^{n/p}w(h^n)$. By \eqref{eq:Gweight} for $s=h$ and $s=h^{-1}$, this is a weight on $\Z$. Let
$f$ and $y$ be the sequences from Theorem~\ref{thm:pair} for $\varphi=\log w_1$, so that
$\sum_n\abs{f(n)}w_1(n)<\infty$ and $\sum_n\abs{y(n)}/w_1(n)<\infty$. Define
\[
F(x)=\sum_{n\in\Z}f(n)\,\chi(xh^{-n}),\qquad Y(x)=\sum_{n\in\Z}\Delta(h)^{-n}y(n)\,\chi(xh^{-n}).
\]
Let $1/p+1/p'=1$. For $p=1$ we take $p'=\infty$,
$\norm{Y}_{\infty,1/w}=\operatorname*{ess\,sup}_x\abs{Y(x)}/w(x)$ and $\abs U^{1/p'}=1$. By the choice of $U$,
\begin{align*}
\norm{\chi(\cdot\,h^{-n})}_{L^p(G,w)}&\le R\,\abs U^{1/p}\,\Delta(h)^{n/p}\,w(h^n)=R\,\abs U^{1/p}\,w_1(n),\\
\Delta(h)^{-n}\norm{\chi(\cdot\,h^{-n})}_{L^{p'}(G,1/w)}&\le
R\,\abs U^{1/p'}\,\frac{\Delta(h)^{-n+n/p'}}{w(h^n)}=\frac{R\,\abs U^{1/p'}}{w_1(n)} .
\end{align*}
So the two series converge absolutely in $L^p(G,w)$ and in $L^{p'}(G,1/w)$, respectively, and
$F'\mapsto\int F'Y\,dx$ is a bounded functional on $L^p(G,w)$. On $U$ we have $F=f(0)=1$ and $Y=y(0)=1$.

Let $s\in G$. By H\"older's inequality the sum of the integrals of the absolute values of
the terms below is at most $W(s)$ times the product of the two sums of norms just
estimated. Thus the interchange and regrouping are justified. The substitution
$x=zh^k$ gives
\begin{align*}
\int F(s^{-1}x)\,Y(x)\,dx
&=\sum_{n,k}f(n)\,\Delta(h)^{-k}y(k)\int\chi(s^{-1}xh^{-n})\,\chi(xh^{-k})\,dx\\
&=\sum_{n,k}f(n)\,y(k)\int\chi(s^{-1}zh^{k-n})\,\chi(z)\,dz\\
&=\sum_{m\in\Z}\Phi_s(m)\sum_{n\in\Z}f(n)\,y(n+m)=0,
\end{align*}
where $\Phi_s(m)=\int\chi(s^{-1}zh^m)\chi(z)\,dz$. Only finitely many $\Phi_s(m)$ are different from $0$, because
$\Phi_s(m)\neq0$ implies that $h^m$ belongs to the relatively compact set $U^{-1}sU$. Consequently the closed
linear span of $\{\lambda_sF:s\in G\}$ is annihilated by $Y$. It is invariant under left translations, it
contains $F\neq0$, and it does not contain $1_U$, since $\int1_UY\,dx=\abs U>0$.
\end{proof}

\section{Weighted Hardy spaces}\label{sec:EV}

Here we use the representation theorem of Esterle and Volberg.
The proof in Section~\ref{sec:single} is independent of that input.

\begin{proof}[Proof of Corollary \ref{cor:EV}]
Let $\sigma\in S^+$. The extension we need is provided by
Esterle and Volberg \cite[Proposition~6.2, p.~217]{EV2002}.
For clarity, we construct such an extension here. As
in \cite[(2.2)]{EV2002}, write
$b_n=\log\bigl(\sup_{p\ge0}\sigma(p)/\sigma(n+p)\bigr)=o(n)$.
Choose strictly increasing integers $N_j\ge3$, $j\ge1$, such that
$b_n/n\le 2^{-j}/1000$ for $n\ge N_j$. Set
\[
 \eta_j=\min\{1/4,1/\log N_{j+1}\},\qquad
 h(t)=\sum_{j\ge1}\frac{2^{-j}}{1+\eta_j t}\quad(t\ge0),\qquad
 g(x)=x h(\log x)\quad(x\ge1).
\]
Take $\omega(n)=\sigma(n)$ for $n\ge0$ and $\omega(-n)=e^{g(n)}$ for $n>0$.
The series defining $h$ can be differentiated twice term by term, and
$h(t),h'(t)\to0$. Thus $g'(x)\to0$. In particular $\omega$ is a weight in our sense,
and $\omega\in\mathcal S$ in the notation of \cite[(3.1)--(3.2)]{EV2002}.
Indeed, for each $\varepsilon>0$ the oscillation
$\abs{\log\omega(r)-\log\omega(s)}$ is at most
$\varepsilon\abs{r-s}+O_\varepsilon(1)$ on each half-line, by $\sigma\in S^+$
on the right and the derivative estimate on the left. Splitting at zero gives
the same bound on $\Z$. Hence the liminf and limsup of
$(\sup_{p\in\Z}\omega(n+p)/\omega(p))^{1/\abs n}$ as $\abs n\to\infty$
lie between $e^{-\varepsilon}$ and $e^\varepsilon$. Letting
$\varepsilon\downarrow0$ gives the required limit.

We verify the four conditions of \cite[Theorem~5.8, p.~214]{EV2002}.
The first summand of $h$ gives
$\sum_{n\ge1}\log\omega(-n)/n^2=\sum_{n\ge1}g(n)/n^2=\infty$
by comparison with $\sum_{n\ge2}1/(n\log n)$.
The function $t h(t)$ is increasing. Hence $g(n)(\log n)/n$ is increasing,
as in condition~(2) with $A=1$.
Since $\eta_j\le1/4$,
\[
 g''(x)=\frac{h'(\log x)+h''(\log x)}{x}
 \le -\frac{\eta_1}{4x(1+\eta_1\log x)^2}.
\]
The right side is eventually less than $-2/x^2$. Thus $g(x)-2\log x$
is eventually concave, so $\omega(-n)/n^2$ is eventually log-concave.
This gives (3) with $\alpha=2>3/2$.
Here we used
$2\eta_j/(1+\eta_j\log x)\le 1/2$ in the derivative of each summand.
For $N_j\le n<N_{j+1}$ we have $h(\log n)\ge2^{-j}/2$.
Consequently
$\limsup_{n\to\infty}b_n/g(n)\le1/500<1/200$, which is condition~(4).

The squared norm in \cite[(3.3)]{EV2002} uses $\omega^2$, and bilateral
invariance there means $SM=M$ \cite[pp.~198--199]{EV2002}. By
Corollary~\ref{cor:lp} there is a nontrivial closed subspace
$M\subset\ell^2(\Z,\omega)$ with this property. By the last assertion of
\cite[Theorem~5.8, p.~214]{EV2002}, $M$ is generated by the nonpositive
translates of coefficient sequences of a zero-free invariant Hardy subspace
of index~$1$.\footnote{In the proof on p.~214 one can retain the exponent
$0<s<1/4$ supplied by Corollary~5.7 on p.~213. This is the range used in
Corollary~5.3 on p.~209 and in the outline on pp.~188--189, although the
opening paragraph of the proof prints $s>1/4$.}
We need only the consequence that some nonzero vector in $M$ vanishes
at every negative index. Indeed, at least one generating sequence is
nonzero and belongs to $M$.

Write $\hat h$ for the coefficients of $h\in H^2_\sigma(\D)$ extended
by zero to negative indices. This embedding is isometric by
\cite[(2.4), (3.3)]{EV2002}. Put
$N=\{h\in H^2_\sigma(\D):\hat h\in M\}$. Then $N$ is nonzero, closed
and $z$-invariant. It is proper, since otherwise every coordinate vector
would belong to $M$ by translation invariance, contradicting density of
their span and $M\ne\ell^2(\Z,\omega)$.

For $\abs\lambda<1$, the series
$\sum_{j\ge0}\lambda^j S^{-j-1}$ converges in operator norm by the root
estimate above and sums to $(S-\lambda I)^{-1}$. For $h\in N$ with
$h(\lambda)=0$, applying this operator to $\hat h$ gives a vector of $M$
whose coefficient at $-k$, $k\ge1$, is $\lambda^{k-1}h(\lambda)=0$.
Thus it represents $h/(z-\lambda)$ in $N$. If every element vanished
at a fixed point of $\D$, repeated division there would force every
element to vanish to infinite order, contrary to $N\ne\{0\}$.
Evaluation at zero therefore maps $N$ onto $\C$, and its kernel is
exactly $zN$. Hence $\dim(N/zN)=1$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Real scalars]\label{rem:scalars}
With Remark~\ref{rem:real}, Proposition~\ref{prop:orbit}, Corollary~\ref{cor:lp}
and Theorems~\ref{thm:gbws} and~\ref{thm:group} hold over $\R$. The orbit
argument uses real coefficients and the real dual. The indicator functions
and Haar integrals in the group argument are already real.

Theorem~\ref{thm:matrix} also holds over $\R$. The kernel argument and
Case~1 of Section~\ref{sec:matrix} are unchanged. In Case~2 the following
estimate replaces Burnside's theorem over either field.

Let $V$ be any real or complex normed space, $E$ a nonzero finite-dimensional
subspace and $W_n$ bounded operators on $V$, $n\in\Z$. Suppose that for
each pair of unit vectors $u,v\in E$ there is a $c\ge0$ such that
$\norm{W_nv}\le c\norm{W_nu}$ for all $n$. Put $r_n=\norm{W_n|_E}$.
Whenever $\norm{v-y}+c\norm{x-u}<1/2$ for unit vectors $x,y\in E$,
the triangle inequality gives $\norm{W_ny}\le c\norm{W_nx}+r_n/2$ for all $n$.
These neighbourhoods cover the product of the two unit spheres. Taking
the largest $c$ in a finite subcover makes the last estimate uniform.
Taking the supremum over $y$ gives $r_n\le 2c\norm{W_nx}$. Hence, with $K=2c$,
\[
 \norm x\,\norm{W_ny}\le K\norm y\,\norm{W_nx}
 \qquad(x,y\in E,\ n\in\Z).
\]

In finite dimension, excluding Case~1 just for $m=0$ gives $\cB_0u=V$
for every $u\ne0$, since this subspace has zero annihilator. Choosing
$B\in\cB_0$ with $Bu=v$ gives the required comparison on $E=V$ with
$c=\sup_n\norm{W_nBW_n^{-1}}$. Set $x=W_n^{-1}z$ and take suprema over
unit $y,z$. Thus $\norm{W_n}\norm{W_n^{-1}}\le K$ for all $n$.
This proves \eqref{eq:c1} for every $v,\psi$, so Case~2 concludes as before.
The same bound makes the diagonal map $D$ below boundedly invertible, and
$W_{n+1}=A_nW_n$ gives the similarity
\[
 (Dx)(n)=\frac{W_nx(n)}{\norm{W_n}},\qquad
 (D^{-1}TDx)(n+1)=\frac{\norm{W_{n+1}}}{\norm{W_n}}x(n)
 \quad(x\in\ell^p(\Z,V),\ 1\le p\le\infty).
\]
\end{remark}

\begin{remark}[Limits for the decay]\label{rem:limits}
The decay in Theorem~\ref{thm:pair} cannot be prescribed arbitrarily, even when $\varphi=0$.
If $f,y\in\ell^1(\Z)$ satisfy \eqref{eq:corr} and $f\ne0$, the continuous functions
$F(t)=\sum_n f(n)e^{int}$ and $Y(t)=\sum_n y(n)e^{-int}$ satisfy $FY=0$,
since the coefficient of $e^{-imt}$ in their product is the sum in \eqref{eq:corr}.
Thus $Y$ vanishes on a nonempty open arc. Suppose $\abs{y(n)}\le\rho(n)$ for $n\ge1$, where
$\rho>0$ is non-increasing and $\sum_{n\ge1}n^{-2}\log(1/\rho(n))=\infty$.
Put $b_n=1+\log(\rho(1)/\rho(n))$. Then $b_n$ is positive and non-decreasing,
$\sum b_n/n^2=\infty$, and the measure $d\nu=Y(t)\,dt/(2\pi)$ satisfies
$\hat\nu(-n)=y(n)=O(e^{-b_n})$. By the Cartwright--Levinson theorem
\cite[Theorem~5.12]{Limani}, such a measure must have full support unless it
vanishes. Consequently $y=0$.
\end{remark}

\begin{remark}[Countably many weights]\label{rem:countable}
The conclusion of Corollary~\ref{cor:lp} can fail for the intersection
associated with an increasing sequence of weights. For example, fix $1/2<\beta<1$. For integers $q\ge1$ put
\[
 \omega_q(n)=
 \begin{cases}
 \exp(q\abs n^\beta/2), & n<0,\\
 \exp(-n/\log(n+2)), & n\ge0.
 \end{cases}
\]
Then $\omega_q\le\omega_{q+1}$, and the first differences of
$\log\omega_q$ have modulus at most $\max\{q/2,1/\log 2\}$. Indeed,
$(x+1)^\beta-x^\beta\le1$ and the derivative of $x/\log(x+2)$ lies
between $0$ and $1/\log 2$ for $x\ge0$. Squaring $\omega_q$ gives
the factors in the definition of $\mathcal E_\beta$ in
\cite[p.~217]{EV2002}. The positive integers are cofinal among the
real parameters $q\ge1$, so they give the same intersection and topology.
Esterle and Volberg \cite[Theorem~6.1]{EV2002} show that the Fr\'echet space
$\bigcap_{q\ge1}\ell^2(\Z,\omega_q)$, with the topology defined by these norms,
has no nontrivial closed translation invariant subspace. See also Atzmon
\cite{AtzmonFrechet}. Theorem~\ref{thm:pair} controls one weight at a time,
and its constant depends on the bound for the first differences.
In this example, $\omega_{q+1}(n)/\omega_q(n)=\exp(\abs n^\beta/2)$
for $n<0$, so the quotient grows faster than any power of $\abs n$.
\end{remark}

\begin{remark}[Unicellular shifts]\label{rem:unicellular}
Let $T$ be an invertible bilateral weighted shift on $\ell^p(\Z)$, $1\le p<\infty$. By Theorem~\ref{thm:gbws} there is
a nontrivial closed subspace $M$ with $TM=M$. Let $E_n$ be the closed linear span of $\{e_k:k\ge n\}$. If the closed
invariant subspaces of $T$ were totally ordered, $M$ would be comparable with each $E_n$.
If $M\subset E_n$ for some $n$, then $M=T^jM\subset E_{n+j}$ for every $j\ge0$,
forcing $M=\{0\}$. Otherwise $E_n\subset M$ for every $n$, and density of the
finitely supported vectors would give $M=\ell^p(\Z)$. Thus $T$
is not unicellular. In the Hilbert space case this also follows from L\"u's result for unilateral
shifts \cite{Lu}. In fact, a zero weight gives two incomparable invariant
coordinate subspaces supported on complementary half-lines. If a bilateral shift were unicellular then its restriction
to $E_0$ and the restriction of its adjoint to $E_0^\perp$ would both be
unicellular unilateral shifts. For the latter use the order-reversing
correspondence given by orthogonal complementation. Both restrictions would
be quasinilpotent. The upper triangular form relative to $E_0\oplus E_0^\perp$
would then make the bilateral shift quasinilpotent as well.
\end{remark}

\begin{remark}[Infinite multiplicity]\label{rem:infinite}
Let $V$ be any real or complex Banach space and $1\le p\le\infty$.
Let $T$ be bounded on $\ell^p(\Z,V)$ with $(Tx)(n+1)=A_nx(n)$ for every
$x$ and $n$, where each $A_n$ is boundedly invertible. Define $W_n,\cB_m$
as in Section~\ref{sec:matrix}, using bounded operators $B$ on $V$.
Here and in Remark~\ref{rem:scalars} any boundedly invertible $W_0$ is
allowed. Replacing $W_n$ by $W_nJ$ with $J=W_0^{-1}$ normalizes $W_0$
to $I$ and conjugates $\cB_m$ to $J^{-1}\cB_mJ$, preserving ranks.

\emph{If $\cB_0$ contains a nonzero finite-rank operator $F$, then $T$
has a nontrivial closed hyperinvariant subspace.}
Case~1 follows from \eqref{eq:Cx0} as before. In Case~2 put $E=\ran F$.
For each $u\ne0$ the subspace $F\cB_0u$ equals $E$. Otherwise some nonzero
$\eta\in E^*$ annihilates it and $\eta F\ne0$ gives Case~1 with $m=0$.
Since $FB\in\cB_0$ whenever $B\in\cB_0$, the estimate of
Remark~\ref{rem:scalars} applies on $E$. Choose $0\ne v\in E$,
$H=FB$ with $B\in\cB_0$ and $Hv=v$, and $\eta\in V^*$ with $\eta(v)=1$.
Then $\psi=\eta H$ satisfies $\psi(v)=1$. Taking $x=HW_n^{-1}z$ and $y=v$ gives
\[
 \abs{\psi(W_n^{-1}z)}\,\norm{W_nv}
 \le K\norm\eta\,\norm v\,\norm{W_nHW_n^{-1}z}\le c_1\norm z .
\]
This is \eqref{eq:c1}, so the choice of $B\in\cB_{-1}$ and the application
of Proposition~\ref{prop:orbit} are unchanged.

In \cite[Theorem~5.2]{MT} each weight is invertible, but
$\sup_n\norm{A_n^{-1}}=\infty$, so the shift itself is not invertible.
It has no nontrivial closed hyperinvariant subspace. Hence its $\cB_0$
contains no nonzero finite-rank operator.
\end{remark}

\section{Growth on one Hilbert fibre}\label{sec:growth}

\subsection{An ordered family}
Let $H\ne\{0\}$ be a complex Hilbert space, $1\le p\le\infty$ and
$X=\ell^p(\Z,H)$. Write $Jv=e_0\otimes v$ and $\pi x=x(0)$.
For a bounded shift on $X$ use the convention
\begin{equation}\label{eq:products}
 (Tx)(n+1)=A_nx(n),\qquad W_0=I,\qquad W_{n+1}=A_nW_n\quad(n\ge0).
\end{equation}
The coordinate formula for $T$ holds at every integer and on every vector.
Only the products starting at zero occur below. For $n\ge1$ put
\[
 R_n=\abs{W_n}^{1/n}=(W_n^*W_n)^{1/(2n)} .
\]
We use the positive functional calculus, also when $W_n$ is singular.

Fix positive integers $k_j\to\infty$. Let $\mathcal A_k$ consist of
the bounded operators $C$ on $X$ such that for some $K_C\ge0$,
\begin{equation}\label{eq:powerbound}
 \norm{T^{k_j}Cx}\le K_C\norm{T^{k_j}x}\qquad(j\ge1,\ x\in X).
\end{equation}
This is a unital algebra. In a product one can multiply the two constants.
It contains the commutant of $T$, with $K_C=\norm C$ there. For the full
sequence of powers this is the Deddens algebra, see
\cite[p.~577]{PS} for its use with operator weights.

\begin{theorem}\label{thm:root}
Suppose that $R_{k_j}$ converges strongly to $R$ on $H$. There is an
increasing family $(M_s)_{s\in\R}$ of closed subspaces of $X$, invariant
under every member of $\mathcal A_k$, such that
\[
 s<c<t,\quad c\in\sigma(R)\qquad\Longrightarrow\qquad M_s\subsetneq M_t .
\]
If $R$ is nonscalar, $T$ has a nontrivial closed hyperinvariant subspace.
No invertibility or commutation of the weights is required.
\end{theorem}

\begin{proof}
The limit $R$ is positive. For $C\in\mathcal A_k$ put $B=\pi CJ$.
At time $n=k_j$, the $n$th coordinate of $T^nx$ equals $W_nx(0)$.
Since $T^nJv$ is supported at $n$, we have
\begin{equation}\label{eq:compressed}
 \norm{R_n^n Bv}=\norm{W_nBv}\le\norm{T^n C Jv}
 \le K_C\norm{T^nJv}=K_C\norm{R_n^n v}.
\end{equation}
The norm identities follow by squaring and using $R_n^{2n}=W_n^*W_n$.
No density argument in $X$ is needed.

Write $\rho(u)=\min(1,\max(0,u))$, $l_a(u)=\rho(a-u)$ and
$h_b(u)=\rho(u-b)$. For $0<a<b$ we have
\[
 \norm{R_n^n l_a(R_n)}\le a^n,\qquad
 \norm{h_b(R_n)y}\le b^{-n}\norm{R_n^n y}.
\]
For the latter estimate use $h_b(u)/\max(b,u)^n$, a continuous function
bounded by $b^{-n}$ whose product with $u^n$ is $h_b(u)$.
Applying \eqref{eq:compressed} to $l_a(R_n)v$ now gives
\begin{equation}\label{eq:cut}
 \norm{h_b(R_n)B l_a(R_n)}\le K_C(a/b)^n\qquad(n=k_j).
\end{equation}
The uniform boundedness principle puts the spectra of $R_{k_j}$ and $R$
in one compact interval. For any continuous function on that interval
the functional calculi converge strongly. Indeed, multiplication preserves
strong convergence on bounded sets, so one first has convergence for
polynomials and then uses uniform approximation. In particular the product
on the left of \eqref{eq:cut} converges strongly, even though both cutoffs vary.
It follows that
\begin{equation}\label{eq:separated}
 h_b(R)\pi C J l_a(R)=0\qquad(C\in\mathcal A_k,\ 0<a<b).
\end{equation}

Define
\[
 M_s=\bigcap_{b>s}\ \bigcap_{C\in\mathcal A_k}\ker\bigl(h_b(R)\pi C\bigr).
\]
These closed subspaces increase with $s$, and composition in $\mathcal A_k$
gives their common invariance. Let $s<d<c<a<t$ with $c\in\sigma(R)$.
Then $a>0$ and $h_d(R)l_a(R)\ne0$, since the product of the two functions
is positive at $c$. Choose $v$ with $h_d(R)l_a(R)v\ne0$. By
\eqref{eq:separated}, $Jl_a(R)v\in M_t$. Testing $C=I$ and $b=d$ excludes
this vector from $M_s$. Finally a nonscalar self-adjoint operator has
at least two spectral points. A threshold strictly between two such
points gives a nonzero proper $M_s$, by applying the strict inclusion
on either side of $s$.
\end{proof}

For a single space one may instead choose $0<a<b$ with both
$l_a(R)$ and $h_b(R)$ nonzero. Fix nonzero $v\in\ran l_a(R)$ and
$w\in\ran h_b(R)$. Then $\ip{w}{\pi CJv}=0$ for every $C\in\mathcal A_k$.
Here and below the Hilbert inner product is linear in its second argument.
The closed linear span of the vectors $CJv$ contains $Jv$, is invariant by
composition and is contained in the kernel of the nonzero functional
$x\mapsto\ip{w}{\pi x}$. At $p=2$ this functional is $\ip{Jw}{x}$.

\begin{corollary}\label{cor:log}
Suppose each $W_{k_j}$ is invertible and
$L_{k_j}=k_j^{-1}\log\abs{W_{k_j}}$ converges strongly to a nonscalar
self-adjoint $L$. Then Theorem~\ref{thm:root} applies with $R=\exp L$.
In particular $T$ has a nontrivial closed hyperinvariant subspace.
\end{corollary}

\begin{proof}
Uniform boundedness and the preceding polynomial argument give
$\exp L_{k_j}\to\exp L$ strongly. These exponentials are $R_{k_j}$,
and $\log(\exp L)=L$ rules out a scalar limit.
\end{proof}

Here is the logarithmic estimate directly. For $CT=TC$ and $n=k_j$
we have $C_{nn}W_n=W_nB$. In the polar decomposition
$W_n=U_n\abs{W_n}$, $U_n$ is unitary, so
\[
 e^{nL_n}B e^{-nL_n}=U_n^*C_{nn}U_n .
\]
If bounded continuous real functions $l,h$ are supported in
$(-\infty,a]$ and $[b,\infty)$ respectively, $a<b$, then
\[
 \norm{h(L_n)B l(L_n)}
 \le \norm{h}_\infty\norm{l}_\infty e^{-n(b-a)}\norm C .
\]
Indeed the two outside factors are $h(L_n)e^{-nL_n}$ and $e^{nL_n}l(L_n)$.
This keeps the order of the weights in \eqref{eq:products}. No uniform
bound on the inverse products occurs.

\begin{corollary}\label{cor:means}
Suppose the $A_n$, $n\ge0$, commute pairwise, satisfy $A_n\ge\theta I$
for some $\theta>0$, and converge strongly to a nonscalar $P$. Then $R_n$
converges strongly to $P$, and $T$ has a nontrivial closed hyperinvariant
subspace.
\end{corollary}

\begin{proof}
All the forward weights and $P$ have spectra in $[\theta,D]$ for a
common $D$, by strong convergence and the order bound. Thus
$\log A_n\to\log P$ strongly, for instance by applying
$u\mapsto\log\max(\theta,u)$. The logarithms commute. Exponentiating
their sum gives the ordered product $W_n$, which is therefore positive.
For $n\ge1$,
\[
 \frac{1}{n}\log\abs{W_n}=\frac{1}{n}\sum_{i=0}^{n-1}\log A_i
 \longrightarrow\log P
\]
strongly by Ces\`aro convergence on each vector. Exponentiating gives the
assertion.
\end{proof}

\subsection{The problem of Hamid and Pearcy}
We spell out the indexing in \cite[Definitions~2.1--2.2, pp.~666--667]{HP}.
The space $H$ there is complex, separable and infinite dimensional.
For $0<\theta<1$ the positive operators $P_j$, $j\in\Z$, have spectra
in $[\theta,1]$. The strong limits $P_{\pm\infty}=\lim_{n\to\infty}P_{\pm n}$
have spectrum $[\theta,1]$ and point spectrum contained in $(\theta,1)$.
The latter restriction concerns the limits. The representative on
$\ell^2(\Z,H)$ moves to the left. In terms of the input coordinate $j$ it is
\begin{equation}\label{eq:HP}
 (T_0x)(j-1)=D_jx(j),\qquad
 D_j=\begin{cases}
 P_j & j<0,\\
 I & j=0,1,\\
 P_{j-1} & j\ge2.
 \end{cases}
\end{equation}
In particular $P_0$ does not occur. Positivity and the spectral bounds
give $\theta I\le D_j\le I$, so the representative is bounded and invertible.

\begin{corollary}[Hamid--Pearcy, Problem 4.4]\label{cor:HP}
If the $P_j$ commute pairwise, every operator unitarily equivalent to
\eqref{eq:HP} admits a strictly increasing family of nonzero proper closed
hyperinvariant subspaces indexed by $(\theta,1)$. For the existence of one
such subspace it suffices to keep the bounds on the weights, commutation
and the strong limit at the negative end with both endpoints in its spectrum.
\end{corollary}

\begin{proof}
Reflect coordinates by $(J_-x)(n)=x(-n)$. Then $J_-T_0J_-$ is the
right shift with $A_n=D_{-n}$. Its central identities are $A_{-1}=A_0=I$,
and $A_n=P_{-n}$ for $n\ge1$. Corollary~\ref{cor:means} gives the
root limit $P_{-\infty}$. Every two distinct thresholds in $(\theta,1)$
have a spectral point strictly between them, and the endpoints ensure
nontriviality at each threshold. Apply Theorem~\ref{thm:root} and
transport the subspaces back. An invertible intertwiner conjugates
the full commutants and preserves closedness and strict inclusion.
\end{proof}

Theorem~4.2 of \cite[p.~672]{HP} assumes in addition either unequal
limits or, for equal limits, a common nonzero proper reducing projection
on which every weight is scalar with value in $(\theta,1)$. Neither
alternative is used here. For instance, on $L^2([\theta,1])$ with
Lebesgue measure one may take every $P_j$ to be multiplication by the
independent variable. The two limits coincide and have no eigenvalues.
For another example take $\theta=1/2$ and give each rational
$q\in(1/2,1)$ one coordinate in $\ell^2$. Set $P_j e_q=q e_q$ for
every $j$. The spectrum is the closure of the diagonal entries,
since outside that closure the diagonal resolvent is bounded.
All eigenvalues are interior despite both endpoints being spectral.

For any bounded invertible operator $S$, hyperinvariance implies
$SM=M$ since $S$ and $S^{-1}$ commute with $S$. The converse for
the scalar model in Section~1 cannot be used in the argument above.
For the ordinary right shift of multiplicity two the sequences taking
values in $\C(1,0)$ form a closed subspace mapped onto itself. Applying
the same map $(a,b)\mapsto(0,a)$ at every site commutes with the shift
and takes some vectors out of that subspace.

\subsection{Comparison with other growth tests}
The use of approximating vectors in tests on powers has a precedent
in Haagerup and Schultz \cite[Definition~3.1 and Lemma~3.2]{HS}.
Their strong limit theorem \cite[Theorem~8.1]{HS} is in a finite-factor
setting. Here convergence is assumed only on one fibre along selected
times, and the ambient space need not be Hilbert.

For clarity, even the existence assertion of Corollary~\ref{cor:HP}
can be deduced from a fixed-vector test in the literature. Ji and Yang
\cite[Proposition~3.4, pp.~11--12]{JY} give hyperinvariance on a separable complex
Hilbert space if
for some $x\ne0$ and unit $y$,
\begin{equation}\label{eq:JY}
 \limsup_{n\to\infty}
 \bigl(\ip{y}{\abs{T^n}^{1/n}y}-\norm{T^nx}^{1/n}\bigr)>0.
\end{equation}
We use real values for the quadratic forms of positive operators.
For the reflected shift the zero block of $\abs{T^n}^{1/n}$ is $R_n$,
since the Gram operator is block diagonal. Choose
$\theta<u<a<b<1$ and unit vectors $v,w$ in the spectral subspaces
of $P_{-\infty}$ for $[\theta,u]$ and $[b,1]$, respectively. Put
$Q_n=\mathbf1_{[0,a]}(R_n)$. Then $Q_nv\to v$ by using a continuous
cutoff equal to one on $[\theta,u]$ and zero above $a$.
Indeed, the complementary projection kills the cutoff applied to $R_n$.
Pass to $n_j$ with $\sum_j\norm{(I-Q_{n_j})v}<1/2$.
The projections commute, so the products of the first $j$ projections
applied to $v$ have successive differences bounded by these summands.
Their limit $v'\ne0$ is fixed by every selected projection. Thus
$\norm{T^{n_j}Jv'}\le a^{n_j}\norm{v'}$, whereas the quadratic forms
at $Jw$ tend to a value at least $b$. This proves \eqref{eq:JY} for
$x=Jv'$ and $y=Jw$. This deduction uses commutation to obtain a
\emph{fixed} slow vector. In \eqref{eq:cut} the low vector can move with $n$.

\begin{remark}[A shift with moving low directions]\label{rem:moving}
We give a shift to which Corollary~\ref{cor:log} applies, although
$\cB_0$ in Remark~\ref{rem:infinite} is scalar and \eqref{eq:JY}
fails for each of $T,T^*,T^{-1},(T^{-1})^*$. The claim concerns these
specific sufficient conditions.

Take $F=\ell^2(\Z)$ and $H=F\oplus F$. On $F$ let $U$ be the ordinary
bilateral shift and $V$ a diagonal unitary with distinct diagonal entries.
In $H$ take the five subspaces
\[
 E_1=F\oplus0,\quad E_2=0\oplus F,\quad
 E_3=\operatorname{graph} I,\quad E_4=\operatorname{graph} U,\quad
 E_5=\operatorname{graph} V .
\]
Choose unitaries $J_i$ taking $E_1$ onto $E_i$. Use the identity, the
interchange and the maps $(x,y)\mapsto2^{-1/2}(x+y,A(x-y))$ for
$A=I,U,V$. Cycle through $i=1,\ldots,5$ periodically as $k=1,2,\ldots$
and let $Q_k$ project orthogonally onto $J_i\{(x,x/k):x\in F\}$.
If $J_i^*v=(x,y)$, then
\[
 \norm{Q_kv}=\frac{\norm{x+y/k}}{\sqrt{1+k^{-2}}},\qquad
 \norm{(I-Q_k)v}=\frac{\norm{y-x/k}}{\sqrt{1+k^{-2}}}.
\]
For each fixed $v\ne0$ both norms are at least $c_v/k$ for all large $k$
with $c_v>0$. In each of the five coordinate systems a nonzero
constant term gives an eventual positive lower bound, and a zero
constant term leaves a nonzero term of order $1/k$. Along each residue
class $Q_k$ converges in norm to the projection $P_i$ onto $E_i$.

For $j\le2$ set $d_j=0$ and $W_j=I$. On the block $2^k\le j\le2^{k+1}$
set
\[
 d_j=\min(j-2^k,2^{k+1}-j),\qquad
 W_j=I+(e^{-d_j}-1)Q_k,\qquad A_j=W_{j+1}W_j^{-1}.
\]
Use the same rule for $A_j$ on the whole axis. The two formulas for $W_j$
agree at every shared endpoint. Each step uses one projection, so the
weights are positive with $\norm{A_j},\norm{A_j^{-1}}\le e$.
The projections cannot all commute since $P_1$ and $P_3$ do not.
At the centres $n_k=3\cdot2^{k-1}$ we have $L_{n_k}=-Q_k/3$,
with nonscalar norm limits $-P_i/3$ along residue classes. At the
endpoints the logarithms vanish.

For $B\in\cB_0$ write $K=\sup_j\norm{W_jBW_j^{-1}}$. Taking the corner
from $Q_kH$ to $(I-Q_k)H$ at $n_k$ gives
$\norm{(I-Q_k)BQ_k}\le K e^{-2^{k-1}}$. Thus $B$ leaves each $E_i$
invariant. The first three force $B=D\oplus D$ and the other two give
$DU=UD$, $DV=VD$. Commutation with $V$ forces $D$ diagonal and
commutation with $U$ makes it scalar. In particular the finite-rank
hypothesis fails on this infinite-dimensional fibre.

Finally work on $\ell^2(\Z,H)$. For $S=T,T^*,T^{-1},(T^{-1})^*$
in that order, the nonzero block of $S^n$ in input column $j$ is
\[
 W_{j+n}W_j^{-1},\qquad W_{j-n}^{-1}W_j,\qquad
 W_{j-n}W_j^{-1},\qquad W_{j+n}^{-1}W_j .
\]
The order here uses self-adjointness of the individual $W_j$.
For the first three operators put $b_n=1$ and for the fourth put
$b_n=e^{d_n/n}$. In a fixed column the $n$th root of the block norm
is at most $b_n+o(1)$, since $\norm{W_m}\le1$,
$\norm{W_m^{-1}}=e^{d_m}$ and $\abs{d_{j+n}-d_n}\le\abs j$.
On a fixed nonzero vector of that column the $n$th root of the output
norm is at least $b_n-o(1)$. Indeed, the middle two blocks are eventually
constant and invertible. In the first block use the $(I-Q_k)$ component
of $W_j^{-1}x(j)$, and in the last the $Q_k$ component of $W_jx(j)$
amplified by $e^{d_{j+n}}$, where $j+n$ is in block $k$. The loss $c/k$
has $n$th root tending to one. A single nonzero column of $x$ gives
the lower bound for $\norm{S^nx}^{1/n}$ because different columns have
different output sites. The Gram operator is block diagonal, so the
upper bound holds for $\ip{y}{\abs{S^n}^{1/n}y}$ first on finitely
supported unit vectors and then on all unit vectors by the uniform
norm bound $e$. Thus the limsup in \eqref{eq:JY} is at most zero
for all four operators.
\end{remark}

\section{One zero-free generator}\label{sec:single}

For a Banach space $E$ of holomorphic functions on $\D$ in which
$Zf(z)=zf(z)$ is bounded, write
\[
 [f]=\overline{\spn}\{Z^nf:n\ge0\}=\overline{\C[z]f}.
\]
Cyclicity means $[f]=E$. The constant polynomial is included. If
evaluations are continuous, $[f]$ has no common zero exactly when $f$
has no zero in $\D$. The question after Problem~3 of Esterle and
Volberg \cite[p.~218]{EV2002} asks for such a \emph{single} generator
of a nonzero proper subspace. The absence of a common zero for an
arbitrary subspace does not supply this generator.

In any of the spaces below let
\[
 \begin{split}
 \mathcal H_1&=\{x\in E:x(0)=1\},\\
 \mathcal F&=\{f\in\mathcal H_1:f(z)\ne0\text{ for all }z\in\D\},\\
 D(f)&=\{x\in E:\abs{x(z)}\le C\abs{f(z)}\text{ on }\D
                   \text{ for some }C\ge0\}.
 \end{split}
\]
For $f\in\mathcal F$, $D(f)=E\cap fH^\infty(\D)$ is a linear space.
The bounded analytic factor need only take this particular $f$ into $E$.
We have $[f]\subset\overline{D(f)}$ when $Z$ is bounded.

\subsection{A nearest point}
\begin{theorem}\label{thm:single}
Let $\sigma\in S^+$ and $E=H^2_\sigma(\D)$. For every
$g\in\mathcal H_1\setminus\mathcal F$ there exists a nearest point
$f\in\mathcal F$. Every such $f$ satisfies
\begin{equation}\label{eq:near}
 0<\norm{f-g}\le\norm{x-g}
 \qquad(x\in\mathcal H_1\cap\overline{D(f)}).
\end{equation}
In particular $g\notin\overline{D(f)}$. Taking $g=1-2z$ gives a
normalized zero-free noncyclic function. Its space $[f]$ is nonzero,
proper, closed and $Z$-invariant, admits division by $z-a$ at every
zero $a\in\D$ of any of its members, and has index one. It is also hyperinvariant.
\end{theorem}

\begin{proof}
The adjacent ratio bounds make $Z$ and the backward shift
$Bx=(x-x(0))/z$ bounded. Since
$\norm{B^n}=\sup_{p\ge0}\sigma(p)/\sigma(p+n)$, its spectral radius
is one. The same ratio bound with $p=0$ gives
$\limsup_n\sigma(n)^{-1/n}\le1$. For $0<r<1$ the estimate
\begin{equation}\label{eq:uniform}
 \sup_{\abs z\le r}\left|\sum_{n\ge m}\widehat{x}(n)z^n\right|
 \le \norm{x}\left(\sum_{n\ge m}r^{2n}\sigma(n)^{-2}\right)^{1/2}
\end{equation}
therefore has a finite right side tending to zero as $m\to\infty$.
All coefficient functionals and all interior point evaluations are continuous.

The set $\mathcal F$ contains $1$. A minimizing sequence in it is bounded,
hence has a weakly convergent subsequence. Its coefficients converge
separately, so \eqref{eq:uniform} gives uniform convergence on each
compact subdisc. The weak limit has value one at zero and is zero-free
by Hurwitz's theorem. Weak lower semicontinuity of the norm proves
attainment. The distance is positive since $g$ has a zero.

Fix any nearest point $f$ and put $h=f-g$. If $p\in D(f)$ and
$p(0)=0$, then $f+tp\in\mathcal F$ for all sufficiently small complex
$t$, since $\abs{p/f}$ is bounded. Expanding $\norm{h+tp}^2$ at
its minimum gives $\ip{h}{p}=0$. For every $x\in D(f)$ use
$p=x-x(0)f$. The continuous complex-linear functional
\begin{equation}\label{eq:annihilator}
 \Lambda(x)=\ip{h}{x}-x(0)\ip{h}{f}
\end{equation}
annihilates $\overline{D(f)}$, and $\Lambda(h)=\norm{h}^2>0$ because
$h(0)=0$. If $x(0)=1$ in this closure then $x-f$ is orthogonal to $h$.
Pythagoras gives \eqref{eq:near}. Thus $[f]$ is proper.
Polynomials are dense by truncation, so $1\notin[f]$. Otherwise
$Z$-invariance would give $[f]=E$. In coefficient language there is
one $\delta>0$ such that for every polynomial $p=\sum_jp_jz^j$,
\begin{equation}\label{eq:polygap}
 \sum_{n\ge0}\left|\mathbf1_{\{0\}}(n)-\sum_{j=0}^np_j\widehat f(n-j)\right|^2
       \sigma(n)^2\ge\delta .
\end{equation}
These are convergent series because $p(Z)f\in E$.

For division, $BZ=I$ and $(I-aB)^{-1}B$ is a bounded left inverse
of $Z-aI$ whenever $\abs a<1$. In particular $(Z-aI)[f]$ is closed.
Adding the line $\C f$ gives a closed subspace of $[f]$ containing
all polynomial multiples of $f$, by polynomial division at $a$.
Consequently
\[
 [f]=(Z-aI)[f]\oplus\C f .
\]
Evaluation at $a$ gives directness since $f(a)\ne0$. The first summand
is precisely the kernel of evaluation on $[f]$. Taking $a=0$ proves
the index assertion and gives a second proof of Corollary~\ref{cor:EV}.
The proof of hyperinvariance is given at the end of this section.
\end{proof}

The distinction between \eqref{eq:annihilator} and the bilinear pairing
in Theorem~\ref{thm:pair} is important. Here
$\ip{h}{x}=\sum_{n\ge0}\conj{\widehat h(n)}\widehat x(n)\sigma(n)^2$.
In particular the same functional annihilates all $z^nf$, including $n=0$.
The construction makes no monotonicity assumption on $\sigma$.

For comparison, \cite[\S5]{EV2001} treats special weights. It would be
too restrictive to require a bounded generator. For example,
$\sigma(n)=\exp(-\sqrt n)$ belongs to $S^+$ since the two suprema of
ratios are $e^{\sqrt n}$ and $1$, respectively. In the notation of
El-Fallah, Kellay and Seip \cite[Theorem~1]{EKS}, take
$\omega=1/\sigma$. Then $\log\omega(n)=o(n)$ and
$\sum_{n\ge1}(\log\omega(n))^2/n^2=\infty$. Their theorem gives
cyclicity of every bounded zero-free function for this weight.

\subsection{A Banach space version}
Reflexivity can be dispensed with if we allow a variational error.
The next assertion about $D(f)$ does not even require $Z$.

\begin{theorem}\label{thm:banach}
Let $E$ be a complex Banach space of holomorphic functions on $\D$ with
continuous point evaluations. Suppose $u\in\mathcal F$.
For every $g\in\mathcal H_1\setminus\mathcal F$ there is $f\in\mathcal F$
with $\norm{f-g}\le\norm{u-g}$ and
\begin{equation}\label{eq:variation}
  0<\norm{f-g}\le 3\norm{x-g}
       \qquad(x\in\mathcal H_1\cap\overline{D(f)}).
\end{equation}
The norm closure of
$\mathcal N=\{f\in\mathcal F:\overline{D(f)}\ne E\}$
is exactly the boundary of $\mathcal F$ relative to $\mathcal H_1$.
If $Z$ is bounded, there is a normalized zero-free noncyclic $f$,
and one can arrange $(1-2z)u\notin\overline{D(f)}$.
\end{theorem}

\begin{proof}
On each compact subdisc the evaluations are pointwise bounded on $E$,
hence uniformly bounded in operator norm. Norm convergence implies
compact convergence and $\mathcal F$ is closed by Hurwitz's theorem.

We include the distance case of Ekeland's principle \cite[Theorem~1.1]{Ek}.
Write $d(x)=\norm{x-g}$. Starting at $u_0=u$, put
\[
 K(x)=\{y\in\mathcal F:d(y)+\tfrac12\norm{y-x}\le d(x)\}.
\]
Choose $u_{n+1}\in K(u_n)$ with
$2d(u_{n+1})\le d(u_n)+\inf_{K(u_n)}d$. Such a point exists by
approximation of the infimum, taking $u_n$ itself in the equality case.
The triangle inequality makes these closed sets nested. The decreasing
sequence $d(u_n)$ converges, and
$\norm{u_m-u_n}\le2(d(u_n)-d(u_m))$ for $m\ge n$.
Thus $u_n\to f\in\bigcap_nK(u_n)$. Any $y\in K(f)$ belongs to every
$K(u_n)$, so $2d(f)\le d(f)+d(y)$ by the choice of steps. In particular
$d(f)\le d(u)$ and
\[
 d(f)\le d(y)+\tfrac12\norm{y-f}\qquad(y\in\mathcal F).
\]

More generally let the coefficient $1/2$ in the last inequality be
$c\in[0,1)$. For $p\in D(f)$ with $p(0)=0$, choose $0<t\le1$ so small that
$f+tp\in\mathcal F$. Convexity gives
\[
 d(f)\le d(f+tp)+ct\norm p
       \le (1-t)d(f)+t d(f+p)+ct\norm p .
\]
Cancel $t$ and use $\norm p\le d(f)+d(f+p)$ to get
$(1-c)d(f)\le(1+c)d(f+p)$. Apply this with $p=y-y(0)f$ for $y\in D(f)$
and pass to $y\to x$ with $x(0)=1$. This gives \eqref{eq:variation}
at $c=1/2$ and also proves \eqref{eq:near} at $c=0$.

Suppose $u$ is a relative boundary point. It belongs to $\mathcal F$ by
closedness. Choose $g\in\mathcal H_1\setminus\mathcal F$ arbitrarily
close to $u$. Then $f\in\mathcal N$ and
$\norm{f-u}\le2\norm{g-u}$. Conversely, for $f\in\mathcal N$ choose
$x\notin D(f)$ and put $p=x-x(0)f$. Since $p/f$ is unbounded,
there are $a\in\D$ with $\abs{f(a)/p(a)}$ arbitrarily small.
The functions $f-(f(a)/p(a))p$ are normalized and vanish at $a$.
Hence $\mathcal N$ lies in the relative boundary, which is closed.
Finally, if $Z$ is bounded choose $g=u-2Zu$, which vanishes at $1/2$.
\end{proof}

There is an earlier route to the qualitative assertion about polynomial
orbits. We give the deduction to distinguish it from the prescribed-target
estimate. For separable $E$ regard $E$ as a real Banach space and take the
real operator algebra of all \emph{complex} polynomials in $Z$.
The closed set consisting of zero and all zero-free functions is nontrivial
by $u$ and $(1-2z)u$. It is closed by compact convergence and Hurwitz's
theorem. Each operator exponential $\exp p(Z)$ acts by multiplication by
$\exp p(z)$, as follows by point evaluation. In the proof of
\cite[Theorem~1, pp.~101--102]{AGK}, Atzmon, Godefroy and Kalton
obtain a nonzero point \emph{in the closed set} whose algebra orbit
is annihilated by a nonzero real functional. The orbit here is complex
linear, hence its closure is a proper complex subspace. Normalize the
point at zero. For nonseparable $E$ every polynomial orbit has separable
closure. See also \cite[Remark~1(1)]{AGK} and \cite[Theorem~2]{AG}.
This argument explains why the basic existence assertion also follows
from the older method. The variation above controls all of $E\cap fH^\infty$
relative to a chosen $g$.

\begin{corollary}\label{cor:division}
Let $E\ne\{0\}$ be a complex Banach space of holomorphic functions
on $\D$. Suppose $Z$ and $Bx=(x-x(0))/z$ are bounded on $E$ and
$\sigma(B)\subset\overline{\D}$. Then some $f\in\mathcal F$ generates
a proper closed invariant subspace with division at every interior point.
It has index one. In particular the question in the introduction of
Esterle \cite[\S1, Definition~3.1]{Esterle2021} has an affirmative answer for the nonzero
spaces of his Definition~3.1.
\end{corollary}

\begin{proof}
First $BZ=I$ by the pointwise formulas away from zero and continuity
at zero. For $\abs a<1$ put $R_a=(I-aB)^{-1}$. The operator $I-ZB$
takes $x$ to the constant function $x(0)$. Moreover
\[
 ((I-ZB)R_ax)(z)=(R_ax)(0)=x(a)\qquad(z\in\D),
\]
by evaluating $x=(I-aB)R_ax$ at $a$. As $E$ is nonzero, some $x$ is nonzero at some $a$. Thus $1\in E$ and the displayed formula gives continuity of
all evaluations, with bound $\norm{(I-ZB)R_a}/\norm1$.
Apply Theorem~\ref{thm:banach} with $u=1$ and use the left inverse $R_aB$
as at the end of the proof of Theorem~\ref{thm:single}. No spectral
upper bound for $Z$ is used.
\end{proof}

For comparison, \cite[Proposition~3.2, Corollary~3.5 and
Proposition~4.1]{Esterle2021} derives continuity of evaluations in
the two-shift setting, relates division to index one and gives a
sufficient condition using bounded evaluation norms along a sequence
approaching the boundary. In $H^2_\sigma$ those norms are
$(\sum_{n\ge0}\abs a^{2n}\sigma(n)^{-2})^{1/2}$ at $a$, by the
orthonormal monomial basis. Monotone convergence shows that this last
condition holds exactly on the summable side of the next theorem.

\subsection{An exact threshold for density}
\begin{theorem}\label{thm:density}
For $\sigma\in S^+$, the set $\mathcal N$ of Theorem~\ref{thm:banach}
is norm dense in $\mathcal F$ in $H^2_\sigma$ if and only if
\begin{equation}\label{eq:threshold}
 \sum_{n\ge0}\sigma(n)^{-2}=\infty .
\end{equation}
In this case normalized zero-free noncyclic functions are dense in
$\mathcal F$. When the sum is finite, $f\in\mathcal F$ belongs to
$\mathcal N$ exactly when $\inf_{\D}\abs f=0$.
\end{theorem}

\begin{proof}
Suppose \eqref{eq:threshold} holds. Given $A>0$ take $m\ge1$ and then
$0<r<1$ sufficiently close to one that
$K=\sum_{n=1}^m r^{2n}\sigma(n)^{-2}>A^2$.
For any $u\in\mathcal F$ there is $w$ with $\abs w=r$ and $\abs{u(w)}\le1$
by the maximum modulus principle applied to $1/u$. The polynomial
\[
 v(z)=\sum_{n=1}^m \frac{\conj w^{\,n}z^n}{\sigma(n)^2}
\]
satisfies $v(0)=0$ and $v(w)=\norm v^2=K$.
Thus $g=u-u(w)v/K$ has value one at zero, vanishes at $w$ and
satisfies $\norm{u-g}<1/A$. All of $\mathcal F$ lies on its relative
boundary, so Theorem~\ref{thm:banach} gives density.

If the sum is finite, \eqref{eq:uniform} with $m=0$ gives
$\norm{x}_\infty\le C\norm x$ on the full disc. A function $f$
bounded away from zero then has $D(f)=E$. Conversely if $D(f)$
is dense, choose $x\in D(f)$ with $\norm{x-1}_\infty<1/2$.
The bound $\abs x\le C_x\abs f$ forces $f$ to be bounded away from
zero. A norm neighborhood of $1$ in $\mathcal F$ consists of such
functions, proving failure of density.
\end{proof}

The equivalence concerns $\overline{D(f)}$, and the polynomial-orbit
density assertion above is one-way. For the particular polynomial
$1-z$ there is a complementary test. It is noncyclic precisely when
$\sum_n\sigma(n)^{-2}<\infty$. Indeed a continuous linear functional
annihilating $z^n(1-z)$ for all $n\ge0$ must take a constant value on
the monomials. By density this value must be nonzero for a nonzero
functional. On the orthonormal basis $z^n/\sigma(n)$ its values are
then square summable exactly in the stated case. Conversely this
summability makes evaluation at $1$ a continuous annihilator.

\subsection{Two tests in a fixed subspace}
For a nonzero closed subspace $M$ with division in $H^2_\sigma$, let
$c_M(r)$ be the infimum of the norms of its members with value one
at zero and no zeros on $\abs z\le r$, $0<r<1$. These classes are
nonempty. In any nonzero member one can divide out the finitely many
zeros on that disc, with multiplicities, and then normalize.
For each real $C$, the inequalities $c_M(r)\le C$ for all such $r$
are equivalent to the existence of $f\in M\cap\mathcal F$ with
$\norm f\le C$. Indeed take $r_j\uparrow1$ and norms at most $C+1/j$.
The compactness argument for Theorem~\ref{thm:single} applies in $M$,
using eventual absence of zeros on each compact subdisc. The converse
uses the same $f$ at every radius. The same argument works with
varying subspaces if one fixed nonzero continuous functional annihilates
all the nonnegative shifts of the chosen vectors. Its equations pass to
the weak limit, which is then noncyclic.

If $M$ is also $Z$-invariant, its least-norm member $f$ with $f(0)=1$
is orthogonal to the constant-term kernel in $M$, in particular to $ZM$.
At a zero $a\in\D$ write $f=(1-z/a)h$ by division, with $h\in M$
and $h(0)=1$. Orthogonality gives
\[
 \norm{Zh}^2+\abs a^2\norm f^2=\abs a^2\norm h^2 .
\]
This excludes a zero if $Z$ is expansive. For instance, when
$\sup_{j\le n}\sigma(j)/\sigma(n)$ is bounded uniformly in $n$, the
equivalent weight $\max_{j\le n}\sigma(j)$ makes $Z$ expansive.
Theorem~\ref{thm:single} uses a different minimization and constructs
its own $M=[f]$. It makes no assertion of single generation for an
arbitrarily prescribed $M$.

\subsection{The commutant of multiplication by the coordinate}
\begin{theorem}\label{thm:mult}
Under the assumptions of Corollary~\ref{cor:division} one may choose
$f\in\mathcal F$ so that
\[
  \{0\}\ne [f]\subseteq M=\overline{E\cap fH^\infty(\D)}\subsetneq E .
\]
The space $M$ is hyperinvariant for $Z$ and admits division at every
interior zero. Both $[f]$ and $M$ have index one.
\end{theorem}

\begin{proof}
Take $f$ from Theorem~\ref{thm:banach} with $u=1$ and $g=1-2z$.
For $a\in\D$ the range of $Z-aI$ is the kernel of evaluation $\delta_a$.
Indeed if $x(a)=0$ and $v=R_ax$ in the notation of
Corollary~\ref{cor:division}, then $v(0)=0$ and
$x=v-aBv=(Z-aI)Bv$. The reverse inclusion is immediate.
Thus $CZ=ZC$ implies, by applying $C$ to $x-x(a)1$,
\[
 (Cx)(a)=(C1)(a)x(a),\qquad
 \abs{(C1)(a)}\norm{\delta_a}=\norm{\delta_a C}\le\norm{\delta_a}\norm C .
\]
Since $\delta_a(1)=1$, the function $C1$ is bounded by $\norm C$ on
the disc. Thus $C$ preserves $D(f)$ and its closure $M$.

For $x\in D(f)$ let $c=x(a)/f(a)$ and write $x-cf=(Z-aI)y$.
Then $y/f$ is bounded near $a$ by continuity and outside a smaller
neighborhood by the bound on $(x-cf)/f$ divided by the distance to $a$.
Thus $y\in D(f)$. It follows that $D(f)\subset(Z-aI)M+\C f$.
The right side is closed since $Z-aI$ has a bounded left inverse.
It lies in $M$, so $M=(Z-aI)M\oplus\C f$ by evaluation at $a$.
This gives division and index one, and the corresponding assertions
about $[f]$ follow by applying the direct sum argument in the proof of
Theorem~\ref{thm:single} to this same $f$. We have used
only the indicated inclusion between the two spaces.
\end{proof}

In the weighted Hardy space even $[f]$ itself is hyperinvariant.
In fact the commutant of $Z$ is the strong operator closure of the
polynomials in $Z$. To see this, write $C1=\sum_{k\ge0}c_kz^k$ for
$CZ=ZC$. Rotation $D_t x(z)=x(e^{it}z)$ is unitary and strongly
continuous in $t$ by polynomial density. On the monomial $z^j$,
\[
 D_t C D_{-t}z^j=\sum_{k\ge0}e^{ikt}c_kz^{j+k}.
\]
Thus the Fourier coefficients of $D_t C D_{-t}$, integrated on each
vector, are $c_k Z^k$ for $k\ge0$ and zero for $k<0$. Indeed they
are bounded operators and monomials span a dense subspace. Taking
Fej\'er means at zero gives strong convergence of polynomials to $C$,
by the approximate identity property on each continuous vector orbit.
Conversely commutation is preserved under strong limits. Every closed
$Z$-invariant subspace is therefore hyperinvariant.

\section{Formal verification}\label{sec:lean}

The following declarations are proved in Lean~4.37.1 with Mathlib v4.37.1.
All names in the tables belong to the namespace \texttt{TI}. Their axiom
dependencies are contained in \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

The exact theorem proves absolute convergence and \eqref{eq:corr}. For an
adjacent ratio bound $C\ge1$, \texttt{exists\_pair\_bounds} gives
$\sqrt{11}\,(9C)^8$. To obtain the stated $K$, the proof uses \eqref{eq:L2}
with $C=e^L$ and conjugates the second vector. The qualitative theorem
\texttt{exists\_pair} gives both weighted $\ell^1$ estimates. The real
pair uses the modulation of Remark~\ref{rem:real}.

Both Hilbert space theorems quantify over the entire commutant and allow
zero weights provided the operator is nonzero. In Proposition~\ref{prop:orbit}
the auxiliary weight is $\norm{x_n}$. For Corollary~\ref{cor:lp} the
\texttt{Coordinates} lemmas verify both directions of the identification
$x=aw$ and its norm formula. A shift by $k$ sends $x(n)$ to
$w(n)x(n-k)/w(n-k)$.
Theorem~\ref{thm:matrix} uses all vectors in the coordinate identity,
including at $p=\infty$. For Theorem~\ref{thm:group} the formal proof
constructs the bounded left translations on $L^p(G,w^p\,dx)$ with regular
left Haar measure. They satisfy the group law and map the common subspace
onto itself.

The similarity in Remark~\ref{rem:scalars} uses only the pairing
condition at $m=0$. The inverse products are explicit in both this statement
and Remark~\ref{rem:infinite}. The finite-rank criterion works over both
fields and gives the real finite-dimensional conclusion with $F=I$ once
singular weights have been handled. The use of the example from
\cite[Theorem~5.2]{MT} is separate.

In Section~\ref{sec:EV} the extension satisfies all four conditions
by \texttt{Hardy.ev62}. The external input \texttt{Hardy.EVIntersection}
asserts that $M$ meets the one-sided coefficient space nontrivially.
The theorem \texttt{Hardy.corollary\_of\_EV58} uses the hypothesis
\texttt{Hardy.EV58} corresponding to the representation in
\cite[Theorem~5.8]{EV2002}. Division in the intersection, the absence
of common zeros and the quotient dimension are proved directly.

In Remark~\ref{rem:limits} the product formula yields a nonempty open set
of zeros. The hypothesis \texttt{CartwrightLevinsonDensity} supplies
the full-support theorem for continuous densities. For
Remark~\ref{rem:countable} the two families of norms define the same
Fr\'echet topology. The nonexistence assertion for the real parameter
family is the hypothesis \texttt{Family.EV61} from \cite[Theorem~6.1]{EV2002}.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}ll@{}}
\hline
Statement & Lean declaration\\
\hline
Theorem~\ref{thm:pair} with the stated $K$ & \texttt{exists\_pair\_exact}\\
Corollary~\ref{cor:lp}, weighted $\ell^p$ & \texttt{lp\_translation\_action}\\
Corollary~\ref{cor:lp}, weighted $c_0$ & \texttt{c0\_translation\_action}\\
Strong closure in Section~1 & \texttt{commutes\_iff\_mem\_laurent\_closure}\\
Two-sided invariance in Section~1 & \texttt{shift\_onto\_iff\_hyperinvariant}\\
Shields's question on $\ell^2(\Z)$ & \texttt{shields\_question\_23}\\
A Hilbert basis indexed by $\Z$ & \texttt{hilbert\_weighted\_shift\_hyperinvariant}\\
Scalar shifts on $\ell^p$, $p<\infty$ & \texttt{weighted\_shift\_hyperinvariant}\\
Theorem~\ref{thm:gbws} & \texttt{gbws\_hyperinvariant}\\
Theorem~\ref{thm:matrix}, $1\le p\le\infty$ & \texttt{finite\_multiplicity\_hyperinvariant}\\
Theorem~\ref{thm:group} & \texttt{lcg\_left\_action}\\
Example after Theorem~\ref{thm:group} & \texttt{reflection\_example}\\
Corollary~\ref{cor:EV}, extension of the weight & \texttt{Hardy.ev62}\\
Corollary~\ref{cor:EV}, conditional deduction & \texttt{Hardy.corollary\_of\_intersection}\\
Lemmas~\ref{lem:move} and~\ref{lem:main} & \texttt{small\_shift}, \texttt{non\_small\_pair}\\
Remark~\ref{rem:k}, all $k\ge1$ & \texttt{exists\_pair\_decay}\\
Remark~\ref{rem:real} & \texttt{exists\_real\_pair\_exact}\\
Proposition~\ref{prop:orbit} & \texttt{hasNHS\_of\_orbit}, \texttt{hasNHS\_of\_shift}\\
Remark~\ref{rem:kappa} & \texttt{hasNHS\_of\_polynomial\_orbit}\\
Remark~\ref{rem:scalars}, real orbits and shifts & \texttt{real\_hasNHS\_of\_orbit}, \texttt{real\_gbws\_hyperinvariant}\\
Remark~\ref{rem:scalars}, real $\ell^p$ & \texttt{real\_lp\_translation\_action}\\
Remark~\ref{rem:scalars}, real $c_0$ & \texttt{real\_c0\_translation\_action}\\
Remark~\ref{rem:scalars}, real group action & \texttt{real\_lcg\_left\_action}\\
Remark~\ref{rem:scalars}, real fibres & \texttt{real\_finite\_multiplicity\_hyperinvariant}\\
Remark~\ref{rem:scalars}, similarity & \texttt{finite\_multiplicity\_similarity}\\
Remark~\ref{rem:limits}, conditional deduction & \texttt{decay\_limit\_of\_cartwrightLevinson}\\
Remark~\ref{rem:countable}, weights and topology & \texttt{Family.ratios}, \texttt{Family.topology\_eq}\\
Remark~\ref{rem:countable}, successive ratios & \texttt{Family.successive\_weight\_growth}\\
Remark~\ref{rem:countable}, conditional deduction & \texttt{Family.countable\_of\_EV61}\\
Remark~\ref{rem:unicellular} & \texttt{invertible\_weighted\_shift\_not\_unicellular}\\
Remark~\ref{rem:infinite}, finite-rank criterion & \texttt{finite\_rank\_hyperinvariant}\\
\hline
\end{tabular}
\end{center}

\subsection*{The new results}
In the next table the same namespace convention applies. The proof
of Theorem~\ref{thm:root} uses \eqref{eq:compressed} on single-site
vectors in the actual $\ell^p$ space. The hypotheses require the
coordinate identity on all vectors. Sampling is expressed by
$k_j\to\infty$. Any initial zero times in the root formulation are
harmless since $W_0=I$. The logarithmic argument uses the positive
functional calculus of the Gram operator. The displayed polar
decomposition is an alternative calculation. For the positive weights
the spectral bound is imposed on each weight, and for
Corollary~\ref{cor:HP} only the negative tail limit is needed.

For Theorem~\ref{thm:single}, the coefficient model uses the nonnegative
part of $\ell^2(\Z)$, with $x_n=\sigma(n)\widehat f(n)$. The adjacent
bounds give finite suprema for all the ratios in $S^+$ by iteration.
The formal proof uses a weak ultrafilter limit, convergence at moving
points and the minimum modulus principle for the zero-free limit step.
The series at each interior point and both weighted square sums in the
coefficient formulation are proved convergent. For Banach spaces the
analyticity and shift identities are on the open disc. In
Corollary~\ref{cor:division} the evaluations start as algebraic linear
maps separating points, and their continuity is deduced. The quotients in
Theorem~\ref{thm:mult} are identified with $\C$ at every $a\in\D$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}ll@{}}
\hline
Statement & Lean declaration\\
\hline
Theorem~\ref{thm:root}, simultaneous invariance & \texttt{root\_subsequence\_chain}\\
Theorem~\ref{thm:root}, nonscalar case & \texttt{root\_subsequence\_hyperinvariant}\\
Corollary~\ref{cor:log} & \texttt{log\_subsequence\_hyperinvariant}\\
Corollary~\ref{cor:means} & \texttt{commuting\_positive\_hyperinvariant}\\
Corollary~\ref{cor:HP}, the original matrix & \texttt{hamid\_pearcy\_operator}\\
Corollary~\ref{cor:HP}, two endpoints & \texttt{hamid\_pearcy\_problem\_4\_4}\\
Corollary~\ref{cor:HP}, the full interval & \texttt{hamid\_pearcy\_chain}\\
Corollary~\ref{cor:HP}, unitary equivalence & \texttt{hamid\_pearcy\_unitary\_chain}\\
Equal limits, rational diagonal & \texttt{HPExample.constant\_example}\\
Multiplicity two, failure of the converse & \texttt{onto\_not\_hyperinvariant}\\
Theorem~\ref{thm:single}, minimum and distance & \texttt{Hardy.closest\_zeroFree}, \texttt{Hardy.closest\_bound}\\
Theorem~\ref{thm:single}, functional \eqref{eq:annihilator} & \texttt{Hardy.closest\_functional}\\
Theorem~\ref{thm:single}, coefficient gap \eqref{eq:polygap} & \texttt{zero\_free\_noncyclic}\\
Theorem~\ref{thm:single}, single generator & \texttt{Hardy.single\_generator}\\
Corollary~\ref{cor:EV}, unconditional & \texttt{Hardy.corollary}\\
Theorem~\ref{thm:banach}, estimate \eqref{eq:variation} & \texttt{analytic\_separation}\\
Theorem~\ref{thm:banach}, relative boundary & \texttt{analytic\_boundary\_iff}\\
Theorem~\ref{thm:banach}, prescribed target $(1-2z)u$ & \texttt{analytic\_noncyclic}\\
Corollary~\ref{cor:division}, evaluations & \texttt{backward\_evaluations}\\
Corollary~\ref{cor:division}, division in $[f]$ & \texttt{esterle\_division}\\
Theorem~\ref{thm:density}, density criterion & \texttt{Hardy.dominated\_density\_iff}\\
Theorem~\ref{thm:density}, polynomial consequence & \texttt{Hardy.dense\_noncyclic}\\
Uniform bounds on compact discs & \texttt{Hardy.discCost\_le\_iff}\\
Theorem~\ref{thm:mult}, the full commutant & \texttt{esterle\_hyperinvariant}\\
Theorem~\ref{thm:mult}, both quotients & \texttt{esterle\_two\_spaces}\\
Hardy commutant & \texttt{Hardy.commutes\_iff\_mem\_polynomial\_closure}\\
Hyperinvariance of $[f]$ in $H^2_\sigma$ & \texttt{Hardy.hyperinvariant\_generator}\\
\hline
\end{tabular}
\end{center}

The comparison file contains the nine earlier statements and ten
additional ones. Its specification is separate from the proofs.
The literature comparisons, including the deduction from \cite{AGK},
and the example of Remark~\ref{rem:moving} are arguments in this paper.
They are not assumptions of the Lean theorems.

\subsection*{Provenance and licence}
This work is primarily AI-generated. Version~3 was prepared using
OpenAI Codex (GPT-6), including parallel agents for proof development,
source checks and review. The earlier version reported OpenAI Codex
and Anthropic Claude Code. Lean checks the formal statements. No
independent human verification of this revision is claimed.
The original text and proofs are licensed by Jianuo Xu under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{0.4pt}

\bibitem{Apostol} C.~Apostol, \emph{Hyperinvariant subspaces for bilateral weighted shifts}, Integral Equations
Operator Theory \textbf{7} (1984), \href{https://doi.org/10.1007/BF01204909}{1--9}.

\bibitem{Atzmon1984} A.~Atzmon, \emph{On the existence of hyperinvariant subspaces}, J. Operator Theory \textbf{11}
(1984), \href{https://jot.theta.ro/jot/archive/1984-011-001/1984-011-001-001.pdf}{3--40}.

\bibitem{AtzmonFrechet} A.~Atzmon, \emph{An operator on a Fr\'echet space with no common invariant subspace with its
inverse}, J. Funct. Anal. \textbf{55} (1984), \href{https://doi.org/10.1016/0022-1236(84)90019-3}{68--77}.

\bibitem{Atzmon2000} A.~Atzmon, \emph{The existence of translation invariant subspaces of symmetric self-adjoint
sequence spaces on $\Z$}, J. Funct. Anal. \textbf{178} (2000), \href{https://doi.org/10.1006/jfan.2000.3660}{372--380}.

\bibitem{Atzmon2001} A.~Atzmon, \emph{Reducible representations of abelian groups}, Ann. Inst. Fourier (Grenoble)
\textbf{51} (2001), \href{https://doi.org/10.5802/aif.1859}{1407--1418}.

\bibitem{Atzmon2005} A.~Atzmon, \emph{Hilbert spaces of entire functions and translation invariant subspaces},
Oberwolfach Reports, Report No.~36/2005, \href{https://ems.press/content/serial-article-files/46010}{2050--2051}.

\bibitem{AG} A.~Atzmon and G.~Godefroy, \emph{An application of the smooth variational principle to the existence of
nontrivial invariant subspaces}, C. R. Acad. Sci. Paris S\'er. I Math. \textbf{332} (2001), \href{https://doi.org/10.1016/S0764-4442(00)01803-6}{151--156}.

\bibitem{AGK} A.~Atzmon, G.~Godefroy and N.~J.~Kalton,
\emph{Invariant subspaces and the exponential map}, Positivity
\textbf{8} (2004), \href{https://doi.org/10.1023/B:POST.0000042837.92132.73}{101--107}.

\bibitem{Beurling} A.~Beurling, \emph{On two problems concerning linear
transformations in Hilbert space}, Acta Math. \textbf{81} (1949),
\href{https://doi.org/10.1007/BF02395019}{239--255}.

\bibitem{Borichev1989} A.~A.~Borichev, \emph{A Titchmarsh-type convolution theorem on the group $\Z$}, Ark. Mat.
\textbf{27} (1989), \href{https://doi.org/10.1007/BF02386370}{179--187}.

\bibitem{Borichev} A.~A.~Borichev, \emph{Completeness of systems of translates and uniqueness
theorems for asymptotically holomorphic functions}, in \emph{Progress in Approximation Theory}
(A.~A.~Gonchar and E.~B.~Saff, eds.), Springer, 1992, \href{https://doi.org/10.1007/978-1-4612-2966-7_12}{285--293}.

\bibitem{BHV} A.~Borichev, H.~Hedenmalm and A.~Volberg,
\emph{Large Bergman spaces: invertibility, cyclicity, and subspaces of
arbitrary index}, J. Funct. Anal. \textbf{207} (2004),
\href{https://doi.org/10.1016/S0022-1236(03)00193-9}{111--160}.

\bibitem{CPS} B.~Chevreau, C.~M.~Pearcy and A.~L.~Shields, \emph{Finitely connected domains $G$, representations of
$H^\infty(G)$, and invariant subspaces}, J. Operator Theory \textbf{6} (1981), \href{https://www.theta.ro/jot/archive/1981-006-002/1981-006-002-008.pdf}{375--405}.

\bibitem{Deddens} J.~A.~Deddens, \emph{Another description of nest algebras},
in \emph{Hilbert Space Operators}, Lecture Notes in Math. \textbf{693},
Springer, 1978, \href{https://doi.org/10.1007/BFb0064662}{77--86}.

\bibitem{Domar1981} Y.~Domar, \emph{Translation invariant subspaces of weighted $\ell^p$ and $L^p$ spaces}, Math. Scand.
\textbf{49} (1981), \href{https://doi.org/10.7146/math.scand.a-11926}{133--144}.

\bibitem{Domar1983} Y.~Domar, \emph{A solution of the translation-invariant subspace problem
for weighted $L^p$ on $\R$, $\R^+$ or $\Z$}, Lecture Notes in Math. \textbf{975} (1983),
\href{https://doi.org/10.1007/BFb0064552}{214--226}.

\bibitem{Domar1997} Y.~Domar, \emph{Entire functions of order $\le1$, with bounds on both axes}, Ann. Acad. Sci. Fenn.
Math. \textbf{22} (1997), \href{https://acadsci.fi/mathematica/Vol22/domar.pdf}{339--348}.

\bibitem{Ek} I.~Ekeland, \emph{On the variational principle},
J. Math. Anal. Appl. \textbf{47} (1974),
\href{https://doi.org/10.1016/0022-247X(74)90025-0}{324--353}.

\bibitem{EKS} O.~El-Fallah, K.~Kellay and K.~Seip,
\emph{Cyclicity of singular inner functions from the corona theorem},
J. Inst. Math. Jussieu \textbf{11} (2012),
\href{https://doi.org/10.1017/S1474748012000035}{815--824}.

\bibitem{Esterle1997} J.~Esterle, \emph{Singular inner functions and biinvariant subspaces for dissymetric weighted
shifts}, J. Funct. Anal. \textbf{144} (1997), \href{https://doi.org/10.1006/jfan.1996.2996}{64--104}.

\bibitem{Esterle2021} J.~Esterle, \emph{Do some nontrivial closed
$z$-invariant subspaces have the division property?}, Algebra i Analiz
\textbf{33} (2021), no.~4, 173--209. English version, St. Petersburg
Math. J. \textbf{33} (2022), \href{https://doi.org/10.1090/spmj/1724}{711--738}.
\href{https://arxiv.org/abs/2005.02695}{arXiv:2005.02695}.

\bibitem{EV2001} J.~Esterle and A.~Volberg, \emph{Analytic left-invariant
subspaces of weighted Hilbert spaces of sequences}, J. Operator Theory
\textbf{45} (2001), \href{https://www.theta.ro/jot/archive/2001-045-002/2001-045-002-003.pdf}{265--301}.

\bibitem{EV2002} J.~Esterle and A.~Volberg, \emph{Asymptotically holomorphic functions and translation invariant
subspaces of weighted Hilbert spaces of sequences}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{35} (2002), \href{https://doi.org/10.1016/S0012-9593(02)01088-1}{185--230}.
\href{https://www.numdam.org/article/ASENS_2002_4_35_2_185_0.pdf}{Numdam text}.

\bibitem{GH} R.~Gellar and D.~A.~Herrero, \emph{Hyperinvariant subspaces of bilateral weighted shifts}, Indiana Univ.
Math. J. \textbf{23} (1974), \href{https://doi.org/10.1512/iumj.1974.23.23065}{771--790}.

\bibitem{HS} U.~Haagerup and H.~Schultz, \emph{Invariant subspaces for
operators in a general $\mathrm{II}_1$-factor}, Publ. Math. Inst. Hautes
\'Etudes Sci. \textbf{109} (2009),
\href{https://doi.org/10.1007/s10240-009-0018-7}{19--111}.

\bibitem{HP} S.~M.~Hamid and C.~Pearcy, \emph{Hyperinvariant subspaces for some operator-weighted bilateral shifts},
Acta Sci. Math. (Szeged) \textbf{72} (2006), \href{https://acta.hu/download.phtml?id=2912}{663--676}.

\bibitem{HH} H.~Hamrouni and K.~H.~Hofmann, \emph{Locally compact groups approximable by subgroups isomorphic to $\Z$
or $\R$}, \href{https://arxiv.org/abs/1604.05885}{arXiv:1604.05885}.

\bibitem{HD} M.~Hazarika and C.~Das, \emph{Spectral radius algebras for bilateral weighted shifts},
Indian J. Pure Appl. Math. (2026), \href{https://doi.org/10.1007/s13226-026-00931-9}{doi:10.1007/s13226-026-00931-9}.

\bibitem{HM} K.~H.~Hofmann and S.~A.~Morris, \emph{The Structure of Compact Groups}, \href{https://doi.org/10.1515/9783110296792}{3rd ed.}, De Gruyter, 2013.

\bibitem{JY} Y.~Ji and B.~Yang, \emph{Asymptotic numerical ranges and
invariant subspaces of operators}, preprint,
\href{https://arxiv.org/abs/2608.21553v2}{arXiv:2608.21553v2}, 8 September 2026.

\bibitem{KP} L.~K\'erchy and C.~Pearcy, \emph{Hyperinvariant subspaces of block-triangular operators on Hilbert space},
\href{https://arxiv.org/abs/2503.13005v1}{arXiv:2503.13005v1} (17 March 2025),
withdrawn in \href{https://arxiv.org/abs/2503.13005v2}{v2} (29 March 2025).

\bibitem{Limani} A.~Limani, \emph{The uncertainty principle in harmonic analysis
--- lecture notes on selected topics}, \href{https://arxiv.org/abs/2604.24900v1}{arXiv:2604.24900v1} (2026).

\bibitem{LS} V.~I.~Lomonosov and V.~S.~Shulman, \emph{Halmos problems and related results in the theory of invariant
subspaces}, Russian Math. Surveys \textbf{73} (2018), \href{https://doi.org/10.1070/RM9793}{31--90}.

\bibitem{Lu} F.~L\"u, \emph{On Rosenthal--Shields' problem}, Acta Math. Sinica (N.S.) \textbf{8} (1992), \href{https://doi.org/10.1007/BF02629939}{189--203}.

\bibitem{MT} V.~M\"uller and Y.~Tomilov, \emph{On the AI's solution to the hyperinvariant subspace problem},
\href{https://arxiv.org/abs/2612.00340}{arXiv:2612.00340} (2026).

\bibitem{OpenAI} OpenAI, \emph{Backward intertwiners and a transitive commutant}, preprint, 27 September 2026,
\href{https://github.com/openai/math/blob/main/preprints/Backward-intertwiners-and-a-transitive-commutant-September-27-2026/paper.pdf}{preprint archive}.

\bibitem{PS} S.~Petrovic and D.~Sievewright, \emph{Deddens algebras and
weighted shifts of infinite multiplicity}, Acta Sci. Math. (Szeged)
\textbf{82} (2016), \href{https://doi.org/10.14232/actasm-014-789-3}{577--595}.

\bibitem{Shields} A.~L.~Shields, \emph{Weighted shift operators and analytic function theory}, in \emph{Topics in Operator
Theory}, Math. Surveys \textbf{13}, Amer. Math. Soc., 1974, \href{https://doi.org/10.1090/surv/013/02}{49--128}.

\bibitem{XuV2} J.~Xu, \emph{Every bilateral weighted shift has a nontrivial
hyperinvariant subspace}, previous version,
\href{https://hexagonmath.org/2612.07899v2}{Hexagon 2612.07899v2},
25 December 2026.
\href{https://github.com/x-jn/bilateral-weighted-shifts-lean/tree/58991889ca801cfbd3086b07294e67808af701be}{Accompanying Lean sources}.

\end{thebibliography}
\end{document}